\documentclass[11pt]{amsart}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm,heightrounded]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage{etoolbox}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\newif\ifanonymous
\anonymousfalse
\newcommand{\papertitle}{Finite graphs are well-quasi-ordered by strong immersion}
\ifanonymous
  \newcommand{\paperauthor}{Anonymous submission}
\else
  \newcommand{\paperauthor}{Michael Nielsen}
\fi
\hypersetup{
  bookmarksdepth=2,
  pdftitle={\papertitle},
  pdfauthor={\paperauthor},
  pdfsubject={Well-quasi-ordering of finite graphs by strong immersion},
  pdfkeywords={strong immersion, well-quasi-ordering, Nash-Williams conjecture, edge cuts}
}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb N}
\newcommand{\G}{\mathcal G}
\newcommand{\J}{\mathcal J}
\newcommand{\Y}{\mathcal Y}
\newcommand{\bd}{\mathfrak B}
\newcommand{\limb}[2]{#1\langle #2\rangle}
\newcommand{\splitoff}{\oslash}
\newcommand{\us}{\_\allowbreak}
\title[Well-quasi-ordering by strong immersion]{\papertitle}
\ifanonymous
  \author[]{Anonymous submission}
\else
  \author[]{Michael Nielsen}
  
  \urladdr{\url{https://orcid.org/0009-0004-9318-049X}}
\fi
\makeatletter
\@itempenalty=\@M
\@beginparpenalty=\@M
\AtBeginEnvironment{thebibliography}{\@itempenalty=\z@}
\newcommand{\keepwithnext}{\@endparpenalty\@M}
\patchcmd{\@specialoutput}{\addpenalty \interlinepenalty}{\addpenalty\z@}{}{\PatchOfSpecialOutputFailed}
\makeatother
\begin{document}
\setlength{\emergencystretch}{1.5em}
\raggedbottom
\addtolength{\topskip}{0pt plus 30pt}
\addtolength{\normaltopskip}{0pt plus 30pt}
\clubpenalties 4 10000 10000 10000 0
\widowpenalties 4 10000 10000 10000 0
\interlinepenalty=5000\relax

\begin{abstract}
We prove that finite undirected graphs, with loops and parallel edges allowed, are well-quasi-ordered by strong immersion. This settles the finite case of a 1965 conjecture of Nash-Williams. Robertson and Seymour proved the statement for weak immersion, in which paths representing edges may pass through the images of other vertices.
\end{abstract}
\maketitle
\ifanonymous\else
\vspace{-1.5\baselineskip}
{\normalfont\Small
\begin{quotation}
\noindent\textsc{AI use.}\hspace{\labelsep}%
An AI-assisted survey of open problems led to the bounded-treewidth case in Cavallaro,
Kawarabayashi and Kreutzer~\cite{ckk}. One session with OpenAI's GPT-6.2-Sol found the initial proof in about an hour. Astra 6.2 and 6.3, and Anthropic's Opus 5.5 and Fable 5.2, helped develop and formalize it in the following weeks. Astra 6.2 wrote a draft, which Fable mostly rewrote into this preprint. Only models have checked all written proofs in full.
\end{quotation}
}
\fi

\ifanonymous\else\removelastskip\vspace{17pt}\fi
\tableofcontents

\section{Introduction}
On the second page of his 1965 paper on infinite trees, Nash-Williams
conjectured that every infinite sequence of graphs contains a graph that
immerses in a later one~\cite[p.~698]{nash65}. In his definition an
edge is represented by a path between the images of its ends, different
edges receive edge-disjoint paths, and a path meets the images of
vertices only at its ends. He noted that the conjecture would imply both
his tree theorem, which extends Kruskal's~\cite{kruskal} to infinite
trees, and V\'azsonyi's conjecture on graphs of maximum degree three.

Robertson and Seymour proved the weak version for finite graphs, in which
a path may pass through the images of other
vertices~\cite[Theorem~1.1]{rs23}. Of the original version,
now called strong immersion, they wrote: ``It seemed to us at one time that
we had a proof of the stronger, but even if it was correct it was very
much more complicated, and it is unlikely that we will write it
down''~\cite[Section~1]{rs23}. In this paper we prove the finite case of Nash-Williams's
strong immersion conjecture.

\begin{theorem}\label{thm:main}
Finite undirected graphs, with parallel edges and loops allowed, are
well-quasi-ordered by strong immersion, where a loop is represented by a
circuit through the image of its vertex. That is, every infinite sequence
\(G_1,G_2,\ldots\) of such graphs contains indices \(i<j\) such that
\(G_i\) has a strong immersion in \(G_j\).
\end{theorem}

The theorem assumes no bound on degrees, on treewidth or on any other
parameter. In particular, it covers graphs of bounded treewidth, for
which Cavallaro, Kawarabayashi and Kreutzer wrote in 2026 that they were aware
of no proof in the literature~\cite[Section~1]{ckk}. We list the earlier
results for undirected graphs in Table~\ref{tab:known}.

\begin{table}[htbp]
\centering
\caption{Well-quasi-ordering of finite undirected graphs by immersion.}\label{tab:known}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Source & Immersion & Class of finite graphs \\
\midrule
Robertson and Seymour~\cite[Theorem~1.1]{rs23} & Weak & All graphs \\
Consequence of~\cite[Theorem~1.6]{rs23} & Strong & Loopless, bounded degree \\
Andreae~\cite[Theorem~1]{andreae86} & Strong & Simple, no strong \(K_{2,3}\) immersion \\
Andreae~\cite[Theorem~2]{andreae86} & Strong & Simple connected, restricted blocks \\
Theorem~\ref{thm:main} & Strong & All graphs \\
\bottomrule
\end{tabular}
\end{table}

As for every well-quasi-order, a class that is closed under the relation
is described by finitely many excluded members. For strong
immersion a fixed excluded graph can be tested in polynomial time, which
gives the following consequence.

\begin{corollary}\label{cor:obstructions}
Let \(\mathcal K\) be a class of finite graphs closed under strong
immersion, so that every graph with a strong immersion in a member of
\(\mathcal K\) belongs to \(\mathcal K\). Then there are finitely many
graphs \(H_1,\ldots,H_m\) such that a finite graph belongs to
\(\mathcal K\) if and only if none of the \(H_i\) has a strong immersion
in it. Consequently membership in \(\mathcal K\) can be decided in
time polynomial in the size of the given graph.
\end{corollary}

We prove the corollary in Section~\ref{sec:consequences}. The proof gives
no way to compute the excluded graphs of a given class, and the exponent
of the polynomial in our test depends on them. For simple graphs, Grohe,
Kawarabayashi, Marx and Wollan prove a cubic-time bound for weak immersion
of a fixed graph and state the same bound for strong immersion~\mbox{\cite[Theorems~5.1 and~5.2]{gkmw}}.

\subsection{Earlier work on the conjecture}
Nash-Williams stated his conjecture for finite and infinite graphs alike.
Andreae later found counterexamples among uncountable
graphs~\cite{andreae03}, and this paper treats the finite case. For finite
graphs, Robertson and Seymour derived the weak statement from a theorem on
hypergraphs, and the marked form of that theorem already gives the strong
statement for loopless graphs of bounded
degree~\cite[Theorem~1.6]{rs23}.

Andreae proved the strong statement for simple graphs with no strong
immersion of \(K_{2,3}\), and for connected simple graphs whose blocks
come from a restricted family that includes complete graphs, cycles and
balanced complete bipartite graphs~\cite{andreae86}. In the same paper he
proposed to study the classes that exclude a fixed graph as a strong
immersion~\cite[p.~288]{andreae86}, which is the route we take. Recent accounts list the conjecture as
open~\cite{ckk,lm}.\footnote{Andreae, whose graphs are simple, reported in 2003 that
Robertson and Seymour had announced a proof for finite graphs in a
preprint of \emph{Graph Minors~XX}~\cite[p.~131]{andreae03}.
We know of no published proof.}

\subsection{What makes the strong relation harder}
Why should the strong relation be so much harder than the weak one? In a
weak immersion a path may pass through the image of any vertex. A vertex
of large degree therefore remains a junction for other paths after it
has been chosen as an image. In
the strong relation, choosing a vertex as the image of a vertex of the
smaller graph closes it to every path that does not end there. When the
chosen vertex has large degree, this one choice can destroy arbitrarily
many paths that were available before it was made. The difficulty
is to keep track of which individual edges a path can still use once
the images are chosen.

Figure~\ref{fig:toy} shows a small instance. Three vertices
\(x_1,x_2,x_3\) lie on a chain, with four parallel edges between
successive vertices and one further edge from \(x_1\) to \(x_3\). If
\(x_2\) is the image of a vertex, then a path from \(x_1\) to \(x_3\)
can only be that one edge, which the parallel edges cannot replace. If
\(x_2\) is skipped instead, a path from \(x_1\) to \(x_3\) can also
pair an edge on the left of \(x_2\) with an edge on its right. This distinction, between an edge that bypasses a
vertex and edges that can be paired at it, drives the whole proof. It
persists in graphs where further vertices lie between the three, and where
the two ends of a single path are chosen by two separate arguments of
the proof.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.35cm,y=1cm]
\coordinate (x1) at (0,0);
\coordinate (x2) at (2,0);
\coordinate (x3) at (4,0);
\foreach \a in {-21,-7,7,21}{
  \draw (x1) to[bend left=\a] (x2);
  \draw (x2) to[bend left=\a] (x3);
}
\draw (x1) to[bend left=40] coordinate[midway] (wire) (x3);
\foreach \i in {1,2,3}{\fill (x\i) circle (2pt) node[below=5pt] {$x_{\i}$};}
\draw[fill=white] (wire) circle (2pt) node[above=4pt] {$y$};
\end{tikzpicture}
\caption{The edge from \(x_1\) to \(x_3\) bypasses \(x_2\). The open
circle \(y\) marks where we subdivide this edge. Every path from
\(x_1\) to \(x_3\) then passes through \(x_2\) or \(y\), and these two
vertices form the boundary at \(x_2\).}
\label{fig:toy}
\end{figure}

\subsection{Excluding a clique, and the theorem with labels}
We begin the proof by exchanging a counterexample for a class with
structure. A counterexample to Theorem~\ref{thm:main} is a \emph{bad}
sequence \(G_1,G_2,\ldots\), in which no graph has a strong immersion in
a later one. We let \(K_t\) be a complete graph large enough for \(G_1\)
to immerse strongly in it. One clique vertex for each vertex of \(G_1\),
one for each of its edges and a further one for each of its loops
suffice.

Strong immersion is transitive, so if \(K_t\) immersed strongly in some
later \(G_j\), then \(G_1\) would too. Hence the whole
tail of the sequence excludes the same clique \(K_t\), and the structure
theorem of Dvo\v{r}\'ak and Wollan for graphs with no strong immersion of
a fixed graph applies to every graph of the tail with constants that
depend only on \(t\)~\cite{dw}. To exclude \(K_4\), for example, means that
no four vertices can be joined in all six pairs by edge-disjoint paths,
each of which avoids the other two vertices. Loops play no further part,
because we delete them from the graphs of the tail and record at every
vertex how many loops it had.

Within a fixed exclusion we prove a stronger statement, which the
induction needs. We give every vertex a label from a well-quasi-order,
and we mark some vertices of bounded degree, each with a linear order on
its incident edges. An \emph{ordered comparison} is a strong immersion in
which labels can only increase, a vertex is marked exactly when its image
is, a marked vertex and its image have the same degree, and the path for
the \(\ell\)th edge at a marked vertex leaves its image by the \(\ell\)th
edge there. Theorem~\ref{thm:ordered} states that, for every \(t\ge3\),
every well-quasi-order of labels and every bound on the degrees of marked
vertices, the loopless graphs with no strong immersion of \(K_t\) are
well-quasi-ordered by ordered comparison. Every class closed under
strong immersion that omits some graph excludes a clique, by the
argument above, so the theorem covers its loopless members.

We need the labels and the marks for the induction over cuts. When we cut
a graph and replace one side by a single new vertex, a label on that
vertex can record the side it replaces, and marking the vertex and
ordering its edges records each individual cut edge.

Our proof handles labels and marks only inside a
fixed exclusion, however. In a sequence that is bad for comparison
with labels, the unlabelled first graph may still immerse in a later one,
and then the argument above produces no excluded clique. Already a single vertex
with one label does not compare into any clique whose
vertices all carry a second, incomparable label.
For weak immersion of loopless graphs, Robertson and Seymour proved the
vertex-labelled theorem~\cite[Theorem~1.5]{rs23}. For strong immersion we do not know
whether Theorem~\ref{thm:main} extends even to graphs with two vertex
colours that immersions must preserve.

\subsection{How the proof goes}
We fix \(t\) and call a vertex \emph{high} when its degree is at least a
threshold \(h\), which depends only on \(t\) and on the bound for the
degrees of marked vertices. Graphs with a bounded number of high vertices
are covered by the bounded-degree theorem of Robertson and Seymour, once
each high vertex is replaced by vertices of degree one that remember it
(Section~\ref{sec:tools}). The difficulty lies with many high vertices,
which we treat by induction on how well they are connected to one
another. For \(k\ge1\) we consider the connected loopless graphs with no
strong immersion of \(K_t\) in which every two high vertices are joined by
\(k\) edge-disjoint paths. The induction starts at \(k=h\) and descends to
\(k=1\), where every connected graph satisfies the condition, and a last
step passes to disjoint unions.

\emph{The descent.} If two high vertices are separated by exactly \(k\)
edges, we cut the graph there and keep each side together with one new
vertex that stands for the other side, which we mark and whose \(k\)
edges we order. Inside such a rooted graph we choose disjoint sets of
vertices, each with a high vertex and with exactly \(k\) boundary edges,
such that the new vertex and at least one other vertex lie outside. We
choose them so that
their union is as large as possible, and we replace every one of them by
a marked vertex as well. What remains has no cut of \(k\) edges between two
high vertices. Each set that was replaced gives a smaller rooted graph
of the same kind, which immerses in the graph it was cut from.

This is the setting of the minimal bad sequence argument of
Nash-Williams~\cite{nash63}: in a minimal bad sequence the smaller rooted
graphs are well-quasi-ordered, so they can serve as labels on the vertices
that replace them. The induction then applies to what remains. Two
comparisons that meet at a cut agree there, because both read the same
order on the same \(k\) edges (Lemma~\ref{lem:glue}). A path that has to
pass through a set with no image follows two of \(k\) edge-disjoint paths
that lead from the cut to a high vertex inside the set.

\emph{The base.} When the high vertices are pairwise
\(h\)-edge-connected, Dvo\v{r}\'ak and Wollan show that, after a bounded
number of them are set aside, the others can be arranged along a line
\(x_1,\ldots,x_n\) so that fewer than \(w\) edges pass by each \(x_i\), for
a constant \(w\)~\cite[Theorem~5]{dw}. The chain of Figure~\ref{fig:toy}
is the model. In Section~\ref{sec:reduction} we reduce the base to graphs
with such a line in which, moreover, at least \(2w\) edges cross the line
between each two successive \(x_i\). The connectivity provides these
edges at all but a bounded number of places, where we add them.

Section~\ref{sec:line} compares two graphs of this kind. We subdivide
every bypassing edge once for each vertex it bypasses, as at \(y\) in the
figure, so that the graph falls into \emph{bands}, one between each two
successive high vertices. One would like to compare two graphs band by
band, each band of the smaller graph with a band of the larger. This
fails because the larger graph has bands left over, and a path that
crosses a skipped band can be forced to continue along one particular
edge on the far side. An edge that bypasses the next high vertex has to
be followed, while the other edges can be paired freely at that vertex.

Our first two steps make the two kinds of edges visible in every
band. We fix a minimum cut between the two ends of the band and find
edge-disjoint paths across the band, one through each edge of the cut,
such that every subdivision vertex is an end of one of them
(Lemma~\ref{lem:packing}). This cut can be arbitrarily large, so its
edges cannot be ordered at a marked vertex as in the descent. Each end
of the band has fewer than \(w\) subdivision vertices, however, so fewer
than \(2w\) paths end at one. Going from band to band, we give \(2w\)
colours to paths of each band, including all these, so that each colour
forms one trail along the whole line (Lemma~\ref{lem:colours}). The
other paths, which begin and end at high vertices, are \emph{ordinary},
as are their cut edges, and we record only their number.

The third step joins comparisons across skipped bands
(Lemma~\ref{lem:join} and Figure~\ref{fig:join}). We compare the part of
a band on the left of its cut with the left part of a band of the larger
graph, and the part on its right with the right part of a later band. A
cut edge of a given colour is then matched at both ends with the edge of
the same colour, and the trail of that colour in the larger graph joins
the two. The ordinary cut edges are matched with ordinary ones, so that
at each skipped high vertex we may pair them as we need.

The gap condition for sequences supplies, for each band of the smaller
graph, an interval of bands of the larger to compare it with, each with
at least as many ordinary paths. It is the case of paths in the theorem
of K\v{r}\'i\v{z}, which Liu and Muzi used in this form~\cite{kriz,lm}.
Because every path
of these families crosses the cut of its band exactly once, the joining
trails
stay outside the two parts that carry the images, so they avoid every
chosen vertex. The overview leaves out the high vertices that are set
aside before the others are arranged along a line, which we replace by
vertices of degree one and restore at the end.

\subsection{What we use and what is new}
The structural input is due to Wollan and to Dvo\v{r}\'ak and Wollan.
Wollan stated that splitting a graph along an edge cut creates no new
immersions when each side has edge-disjoint paths from the cut edges to
one of its vertices~\mbox{\cite[Lemma~3]{wollan}}.
Dvo\v{r}\'ak and Wollan used this to describe the graphs that exclude a
fixed strong immersion, with the linear arrangement of highly connected
vertices as the main step~\mbox{\cite[Theorems~4 and~5]{dw}}. Marx and Wollan had
similarly described highly edge-connected graphs with no strong clique
immersion~\cite[Theorem~7.6]{mw}, and the arrangement rests on a
separator theorem of Dvo\v{r}\'ak and Klimo\v{s}ov\'a for graphs that
exclude a fixed strong immersion~\mbox{\cite[Theorem~5]{dk}}. We use the
arrangement only through the statement of~\mbox{\cite[Theorem~5]{dw}}, which we
quote as Theorem~\ref{thm:dw}.

For the descent, the closest earlier arguments are Andreae's and one for
Eulerian digraphs. Andreae split a minimal bad sequence of rooted
labelled graphs into rooted branches, let each branch inherit the label
of the root of its parent, and immersed a branch in its parent along
edge-disjoint paths~\cite[pp.~296--297]{andreae86}. Cavallaro,
Kawarabayashi and Kreutzer
contract one side of a cut to a vertex, order the cut edges, transport the
order along a linkage and immerse the smaller rooted piece in the larger
one~\mbox{\cite[Definition~3.30 and Claims~6.2.3--6.2.4]{ckk}}.
Lunel and Maria argue similarly for plane graphs, where the cut edges are
subdivided on a boundary curve and carry the circular order of the
embedding~\cite[Section~6]{lunel}.

The last two papers apply the argument to graphs of bounded carving
width, which bounds the degrees of a loopless graph. Our rooted graphs
have no uniform degree bound. For paths through a side with no image,
Cavallaro, Kawarabayashi and Kreutzer record at the new vertex which
linkages that side allows~\mbox{\cite[Definition~3.33]{ckk}}, whereas
we route them along the paths that witness the minimum cut. The use of
smaller rooted graphs as labels is also found in the work of
Liu and Thomas~\cite{lt}. Robertson and Seymour~\cite[(3.3)]{rs4} and
Geelen, Gerards and Whittle~\cite{ggw} compare two graphs through the
rooted parts of their decompositions.

For the bands, Liu and Muzi used the gap theorem to keep the
capacity of bundles of parallel edges across skipped vertices of a
directed path~\cite[Lemma~3.2]{lm}. Chudnovsky and Seymour used a
gap theorem to route ordered sets of crossing edges across skipped
vertices of a tournament~\cite[Theorem~2.2 and Sections~4--5]{cs}. These
orders agree along paths between cuts of equal size with no smaller cut
between~\mbox{\cite[(5.1)]{cs}}. Giannopoulou, Pilipczuk, Raymond, Thilikos
and Wrochna used such paths to delete part of an undirected graph and
rejoin the rest~\mbox{\cite[proof of Theorem~4]{gprtw}}. To join separate immersions of a
series-parallel block's two truncations, Liu and Muzi could freely
pair selected cut edges in distinct blocks~\mbox{\cite[proof of Lemma~5.1, Claims~1--2]{lm}}.
In our bands, bypassing edges can force continuations. To our knowledge,
tracking these with \(2w\) colours across cuts of unbounded size is new.
We still pair ordinary paths freely at skipped high vertices
(Lemmas~\ref{lem:packing}, \ref{lem:colours} and~\ref{lem:join}).

In Section~\ref{sec:architecture} we deduce Theorem~\ref{thm:main} from
Theorem~\ref{thm:ordered}, and Theorem~\ref{thm:ordered} from two
propositions. The descent, Proposition~\ref{prop:descent}, rests on the
gluing lemma and on a minimal bad sequence of rooted graphs
(Section~\ref{sec:tree}). The base, Proposition~\ref{prop:base}, follows
in Section~\ref{sec:reduction} from the structure theorem and from
Theorem~\ref{thm:line} on graphs with a line of sites, which
Section~\ref{sec:line} proves. Section~\ref{sec:tools} supplies the tools
on quasi-orders and on prescribed incidences, and
Section~\ref{sec:consequences} proves Corollary~\ref{cor:obstructions} and
returns to the countable case. Appendix~\ref{app:checks} describes the
Lean development, which proves Theorems~\ref{thm:main}
and~\ref{thm:ordered}, and the finite tests.

\section{Definitions and the reduction to an excluded clique}\label{sec:architecture}

This section fixes the relation we compare graphs by, states the theorem
for a fixed excluded clique, and derives both main theorems from two
propositions proved later.

\subsection{Strong immersions and ordered comparisons}
From here on all graphs are undirected and, except in
Section~\ref{sec:countable}, finite. Parallel edges are allowed, and
they are distinct edges, so that degrees and the sizes of cuts count them
separately. Loops are allowed in Theorem~\ref{thm:main} and
Corollary~\ref{cor:obstructions} and in their proofs, in the definition
of a strong immersion and in the first statement of
Lemma~\ref{lem:compose} with its proof. All other graphs are loopless.

A \emph{trail} is a walk, possibly of length zero, that uses
no edge twice, a \emph{path} is a trail that visits no vertex twice, and
a \emph{circuit} is a closed trail of positive length whose vertices are
distinct, except that the first is also the last. A loop is a circuit,
as are two parallel edges.

A \emph{strong immersion} of \(H\) in \(G\) consists of an injection
\(\phi\colon V(H)\to V(G)\) and a \emph{route} in \(G\) for every edge of
\(H\). The route of an edge with ends \(u\ne v\) is a path from
\(\phi(u)\) to \(\phi(v)\), and the route of a loop at \(v\) is a circuit
through \(\phi(v)\). The routes are pairwise edge-disjoint, and a route
meets the set \(\phi(V(H))\) of \emph{branch vertices} only in the images
of the ends of its edge.

When we construct an immersion, we often obtain for an edge with distinct
ends only a trail that meets the branch vertices at its first and at its
last vertex and nowhere else. Such a trail contains a path with the same
first and the same last edge, and we take this path as the route. To find
it, we delete the part of the trail between two occurrences of a vertex
for as long as some vertex occurs twice. The first and the last vertex
occur only once, so the first and the last edge are never deleted.
Likewise, a closed trail of positive length that meets the branch
vertices only at its base contains a circuit through the base. We obtain
it by the same deletions from the part of the trail up to its first
return to the base.

For a set \(X\) of vertices of \(G\) we write \(\delta_G(X)\) for the set
of edges with exactly one end in \(X\), the \emph{boundary edges} of
\(X\) in \(G\). Two distinct vertices are
\emph{\(k\)-edge-connected} in \(G\) if every set \(X\) that contains
exactly one of them has \(|\delta_G(X)|\ge k\), which by Menger's theorem
means that \(k\) pairwise edge-disjoint paths join them. We use Menger's
theorem also for two disjoint sets of vertices: the largest number of
pairwise edge-disjoint paths from one set to the other equals the least
number of edges that separate the two sets.

A quasi-order is a \emph{well-quasi-order} if every infinite sequence of
its elements has an earlier term that lies below a later one, and we call
a sequence without such a pair \emph{bad}. We use the standard facts that
finite sets ordered by equality, finite products and finite disjoint
unions of well-quasi-orders are well-quasi-orders, and that an infinite
sequence in a well-quasi-order has an infinite nondecreasing subsequence.

The comparison for loopless graphs carries extra data. For a
well-quasi-order \(Q\), we consider loopless graphs in which every vertex
has a label in \(Q\) and some vertices are \emph{marked}, each marked
vertex with a linear order on its incident edges. An \emph{ordered
comparison} from such a graph \(H\) to another such graph \(G\) is a
strong immersion of \(H\) in \(G\) with three further properties. The
label of each vertex of \(H\) lies below the label of its image. A vertex
is marked if and only if its image is, and then the two have the same
degree. Finally, the route of the \(\ell\)th edge at a marked vertex
\(v\) contains the \(\ell\)th edge at \(\phi(v)\). A marked vertex that
is not an image puts no condition on the routes through it.

Marked vertices will have bounded degree, and the proof ties the bound to
a threshold. Throughout the paper \(h\) denotes an integer, whose range
we fix in Section~\ref{sec:fixed}. A vertex is \emph{high} if its degree
is at least \(h\) and \emph{low} otherwise, and a \emph{decorated graph}
is a loopless graph with labels in \(Q\) and with marks as above in which
every marked vertex is low. We say that a class of loopless graphs has
the \emph{ordered well-quasi-ordering property} if, for every
well-quasi-order \(Q\), every infinite sequence of decorated graphs from
the class contains an ordered comparison from an earlier term to a later
one. The property thus refers to the threshold \(h\).

\begin{lemma}\label{lem:compose}
Strong immersion is transitive, and the composition of two ordered
comparisons is an ordered comparison.\keepwithnext
\end{lemma}

\begin{proof}
Suppose that \(\phi\) immerses \(H\) in \(G\) and that \(\psi\) immerses
\(G\) in \(G'\). In the route of an edge \(e\) of \(H\) we replace every edge by
its own route in \(G'\) and obtain a trail \(T_e\) in \(G'\), and these
trails are pairwise edge-disjoint because the routes of each immersion
are. A route of \(\psi\) meets \(\psi(V(G))\) only at the images of the
ends of its edge. Hence the vertices of \(\psi(V(G))\) on \(T_e\) are the images
of the vertices on the route of \(e\), in the same order, and so
\(T_e\) meets \(\psi\phi(V(H))\) only at its first and its last vertex.

By the remark on trails, \(T_e\) contains a path between the images
of the ends of \(e\), or a circuit through the image of its base when
\(e\) is a loop. These paths and circuits form a
strong immersion of \(H\) in \(G'\) with vertex map \(\psi\phi\). Labels,
marks and degrees compose, and the first edge of \(T_e\) at the image of
a marked vertex is the edge the two orders prescribe.
\end{proof}

\subsection{The theorem for a fixed clique}\label{sec:fixed}

\begin{theorem}\label{thm:ordered}
For every integer \(t\ge3\), every well-quasi-order \(Q\) and every
integer \(D\ge0\), the finite loopless graphs with no strong immersion of
\(K_t\), with labels from \(Q\) and with marks at some vertices of degree
at most \(D\), are well-quasi-ordered by ordered comparison.
\end{theorem}

For the proof we fix \(t\ge3\). The theorem of Dvo\v{r}\'ak and Wollan,
which we state as Theorem~\ref{thm:dw}, provides integers \(a,w,p\ge1\)
that depend only on \(t\), and we put \(b=2w\). The threshold may be any
integer \(h\ge8w\). It stays fixed until the proof of
Theorem~\ref{thm:ordered} chooses its value, and
Table~\ref{tab:constants} lists the constants.

\begin{table}[htbp]
\centering
\caption{The constants of the proof. All but \(h\) and \(k\) depend
only on \(t\).}\label{tab:constants}
\begin{tabular}{@{}ll@{}}
\toprule
Constant & Role \\
\midrule
\(t\) & the graphs of \(\G\) have no strong immersion of \(K_t\) \\
\(a,w,p\) & the constants of Theorem~\ref{thm:dw} for \(t\) \\
\(b=2w\) & number of colours, and lower bound for the cuts across a line of sites \\
\(h\ge8w\) & a vertex is high if its degree is at least \(h\) \\
\(k\) with \(1\le k<h\) & number of edges of the cuts in the descent \\
\bottomrule
\end{tabular}
\end{table}

We write \(\G\) for the class of connected loopless graphs with no strong
immersion of \(K_t\) and, for \(k\ge1\), we write \(\G^k\subseteq\G\) for
the graphs in which every two high vertices are \(k\)-edge-connected. A
graph with fewer than two high vertices satisfies the condition for every
\(k\), and every connected graph satisfies it for \(k=1\), so that
\(\G^1=\G\). We derive the theorem from a base case at high connectivity
and a descent in \(k\).

\begin{proposition}\label{prop:base}
For every integer \(h\ge8w\), the class \(\G^h\) has the ordered
well-quasi-ordering property for the threshold \(h\).
\end{proposition}

\begin{proposition}\label{prop:descent}
Let \(h\ge8w\) and \(1\le k<h\). If \(\G^{k+1}\) has the ordered
well-quasi-ordering property, then so does \(\G^k\).
\end{proposition}

We prove Proposition~\ref{prop:descent} in Section~\ref{sec:tree}, where
graphs are cut along \(k\) edges, and Proposition~\ref{prop:base} in
Sections~\ref{sec:reduction} and~\ref{sec:line}, where graphs are
compared along a line.

\begin{proof}[Proof of Theorem~\ref{thm:ordered}]
For the given \(D\) we choose the threshold \(h=\max\{8w,\,D+1\}\). A
vertex of degree at most \(D\) is then low, so the graphs of the theorem
are decorated graphs. By Proposition~\ref{prop:base} and \(h-1\)
applications of Proposition~\ref{prop:descent}, the class \(\G^1=\G\) has
the ordered well-quasi-ordering property. Every component of a loopless
graph with no strong immersion of \(K_t\) belongs to \(\G\), and by
Lemma~\ref{lem:unions} the property passes from a class to all the finite
disjoint unions of its members.
\end{proof}

\subsection{Loops}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose that \(G_1,G_2,\ldots\) is a bad sequence, and let \(t\) be the
larger of \(3\) and \(|V(G_1)|+2|E(G_1)|\). We immerse \(G_1\) in \(K_t\)
by an injection of its vertices, routing every edge with distinct ends
through one further vertex of the clique and every loop along a triangle
through two further vertices, where the further vertices are different
for different edges. These routes are pairwise edge-disjoint, and the
further vertices are not branch vertices, so the immersion is strong. If
\(K_t\) had a strong immersion in some \(G_j\) with \(j\ge2\), then by
Lemma~\ref{lem:compose} so would \(G_1\), contrary to the choice of the
sequence. Hence no \(G_j\) with \(j\ge2\) has a strong immersion of
\(K_t\).

We now delete the loops of every \(G_j\) with \(j\ge2\) and label each
vertex by the number of loops it had, as Robertson and Seymour do for
weak immersion~\cite[Section~1]{rs23}. The resulting graphs \(G_j^-\) are
loopless subgraphs of the \(G_j\), so they have no strong immersion of
\(K_t\), and their labels come from the well-quasi-order \(\N\).
Theorem~\ref{thm:ordered}, with no marked vertices, yields \(2\le i<j\)
and a strong immersion of \(G_i^-\) in \(G_j^-\) under which no vertex is
sent to a vertex with fewer loops. We send the loops at each vertex of
\(G_i\) to different loops at its image, each of which is a circuit
through that image, and obtain a strong immersion of \(G_i\) in \(G_j\),
which contradicts the choice of the sequence.
\end{proof}

We let the first graph fix the clique because the constants of the
structure theorem depend on the excluded graph. A bound on a cut or on a
degree that grew along the sequence would be of no use, since the gap
condition and the bounded-degree theorem compare graphs that share one
set of constants.

\section{Tools}\label{sec:tools}

The proof rests on three lemmas about quasi-orders and two about graphs
in which the edges at some vertices are prescribed. All five are known
or routine. We prove them here, in the forms that the later sections
use, so that the comparison of graphs in Sections~\ref{sec:tree}
to~\ref{sec:line} needs only Menger's theorem, standard facts
about well-quasi-orders and the two imported
theorems, Theorem~\ref{thm:dw} and the marked hypergraph theorem of
Robertson and Seymour.

\subsection{Minimal bad sequences}
The first lemma is the minimal bad sequence argument of
Nash-Williams~\cite{nash63}. We apply it once in this section and once
in Section~\ref{sec:tree}.

\begin{lemma}\label{lem:minimal}
Let \(\le\) be a quasi-order on a set \(\mathcal X\) of finite objects,
each with a size in \(\N\), and let every \(X\in\mathcal X\) have a set of
\emph{children} in \(\mathcal X\), each of which is smaller than \(X\) and
lies below \(X\). If \(\mathcal X\) is not a well-quasi-order, then it has
a bad sequence \(X_1,X_2,\ldots\) such that the children of all its terms
together form a well-quasi-order.
\end{lemma}

\begin{proof}
We choose \(X_1\) as small as possible among the first terms of bad
sequences, then \(X_2\) as small as possible among the second terms of
bad sequences that begin with \(X_1\), and so on. Suppose that the
children admit a bad sequence \(Y_1,Y_2,\ldots\), where \(Y_m\) is a
child of \(X_{i(m)}\). Discarding an initial part of this sequence, we
may assume that \(i(1)\le i(m)\) for all \(m\). Then the sequence
\(X_1,\ldots,X_{i(1)-1},Y_1,Y_2,\ldots\) is bad, because a relation
\(X_j\le Y_m\) with \(j<i(1)\) would give \(X_j\le Y_m\le X_{i(m)}\)
with \(j<i(m)\). Since \(Y_1\) is smaller than \(X_{i(1)}\), this
contradicts the choice of the term \(X_{i(1)}\).
\end{proof}

\subsection{The gap condition for sequences}
The second lemma compares sequences whose successive terms are joined by
links with weights, and an embedding may skip a stretch of the larger
sequence only if every link of that stretch is at least as heavy as the
link it replaces. This is the case of paths in the gap theorem of
K\v{r}\'i\v{z} for trees~\mbox{\cite[Corollary~1.8 and Theorem~3.4]{kriz}}, which Liu and Muzi state for
rooted trees~\mbox{\cite[Theorem~2.1]{lm}} and apply to directed
paths~\mbox{\cite[Lemma~3.2]{lm}}. For weights that are natural
numbers it has a short proof by Lemma~\ref{lem:minimal}, which we
include.

A \emph{weighted path} over a well-quasi-order \(Q\) is a finite nonempty
sequence of \emph{nodes} with labels in \(Q\), in which every two
successive nodes are joined by a \emph{link} with a weight in \(\N\). An
\emph{embedding} of a weighted path \(P\) in a weighted path \(P'\) is a
strictly increasing map \(\eta\) from the nodes of \(P\) to those of
\(P'\) with two properties. The label of every node lies below the label
of its image, and for every two successive nodes \(u,u'\) of \(P\), every
link of \(P'\) between \(\eta(u)\) and \(\eta(u')\) has weight at least
the weight of the link from \(u\) to \(u'\).

\begin{lemma}\label{lem:gap}
For every well-quasi-order \(Q\), the weighted paths over \(Q\) are
well-quasi-ordered by the embedding relation defined above.
\end{lemma}

\begin{proof}
Embeddings compose, so they define a quasi-order. We measure a path by
its number of nodes. In every path with at least two nodes we fix a link
of minimum weight, and we let the children of the path be the two
paths into which the removal of this link divides it.
Both are smaller, and the inclusion embeds them in the path. Suppose
that the lemma fails, and let \(P_1,P_2,\ldots\) be a bad sequence as in
Lemma~\ref{lem:minimal}, so that the children of its terms together form
a well-quasi-order \(\mathcal S\).

Only finitely many \(P_i\) have a single node, since among infinitely
many the label of one would lie below the label of a later one, and the
earlier path would then embed in the later. For each of the others we
write \(\mu_i\) for the weight of the link we fixed and \(P_i^-\) and
\(P_i^+\) for the children before and after it. The triples
\((P_i^-,\mu_i,P_i^+)\) lie in the well-quasi-order
\(\mathcal S\times\N\times\mathcal S\), so there are \(i<j\) for which
\(P_i^-\) embeds in \(P_j^-\), \(P_i^+\) embeds in \(P_j^+\), and
\(\mu_i\le\mu_j\).
Together the two embeddings map the nodes of \(P_i\) to those of \(P_j\).
The only link of \(P_i\) for which the condition on weights is new is the
one of weight \(\mu_i\) between \(P_i^-\) and \(P_i^+\). Every link of
\(P_j\) has weight at least \(\mu_j\ge\mu_i\), so the condition holds,
and \(P_i\) embeds in \(P_j\), a contradiction.
\end{proof}

When all weights are zero, an embedding is an order-preserving injection
that lowers no label, and Lemma~\ref{lem:gap} is Higman's lemma for
nonempty finite sequences~\mbox{\cite[Theorem~4.3]{higman}}. In this form it gives the third
lemma.

\begin{lemma}\label{lem:unions}
If a class \(\mathcal C\) of loopless graphs has the ordered
well-quasi-ordering property, then so does the class of finite disjoint
unions of members of \(\mathcal C\).
\end{lemma}

\begin{proof}
We fix \(Q\) and an infinite sequence of decorated graphs, each of which
is a disjoint union of members of \(\mathcal C\). For every term we fix
one way to write it as such a union, and we call the members that occur
its \emph{summands}. A term without summands has no vertices, and the
empty map is an ordered comparison from it to the next term, so we may
assume that every term has a summand.

By Lemma~\ref{lem:compose} and the hypothesis, the decorated members of
\(\mathcal C\) are well-quasi-ordered by ordered comparison. We write
each term of the sequence as a weighted path whose nodes are labelled by
its summands, in any order, and whose links have weight zero.
Lemma~\ref{lem:gap} gives two of the terms, an earlier and a later one,
and an injection from the summands of the first to those of the second
with an ordered comparison from every summand to its partner. These
comparisons use different summands of the later graph, and their union
is an ordered comparison between the two terms.
\end{proof}

\subsection{Bounded degree}
The fourth lemma is the case of bounded degree, which is a form of the
marked hypergraph theorem of Robertson and Seymour.

\begin{lemma}\label{lem:bounded}
The class of loopless graphs of maximum degree less than \(h\) has the
ordered well-quasi-ordering property.
\end{lemma}

In a decorated graph of this class every vertex may be marked. The
theorem of Robertson and Seymour concerns hypergraphs, and we apply it to
the hypergraph that has one vertex for each edge of the graph and one
hyperedge for each vertex. When all hyperedges are marked, the theorem
controls every incidence at every branch vertex, which is what makes the
resulting immersion strong. Lunel and Maria observe that the same
theorem gives a well-quasi-order for immersions that respect cyclic
orders of incident edges in graphs of bounded
degree~\cite[Section~3.2]{lunel}.

\begin{proof}[Proof of Lemma~\ref{lem:bounded}]
The \emph{transpose} of a loopless graph \(G\) is the hypergraph with
one vertex for each edge of \(G\) and one hyperedge for each vertex
\(v\) of \(G\), incident with the edges of \(G\) at \(v\). Several
hyperedges may have the same set of vertices, and this set may be empty.

For decorated graphs \(G_1,G_2,\ldots\) of maximum degree less than \(h\)
we apply the marked hypergraph theorem~\cite[Theorem~1.6]{rs23} to their
transposes, with all hyperedges marked and with the bound \(h-1\) on
their sizes. We label a
hyperedge by the label of its vertex together with one bit that says
whether the vertex is marked. We order it by the incidence order of
its vertex if the vertex is marked and arbitrarily otherwise.

The theorem provides \(i<j\) and the following objects. Every vertex
\(v\) of \(G_i\) is sent to a vertex \(\phi(v)\) of \(G_j\), injectively,
with a label at least that of \(v\) and with the same bit. Every edge
\(e\) of \(G_i\) is sent to a nonempty set \(\Phi(e)\) of edges of
\(G_j\) that is connected, in the sense that one can pass from any of its
edges to any other through edges of the set that successively share an
end. The sets \(\Phi(e)\) are pairwise disjoint. Moreover, because all
hyperedges are marked, \(\phi(v)\) has the same degree as \(v\), and for every \(\ell\) the \(\ell\)th
edge at \(\phi(v)\) lies in \(\Phi(e)\), where \(e\) is the \(\ell\)th edge
at \(v\).

Every edge at a vertex \(\phi(v)\) is thus accounted for. Hence, for an
edge \(e\) with ends \(u\) and \(v\), the set \(\Phi(e)\) contains exactly one
edge at \(\phi(u)\) and one at \(\phi(v)\), and no edge at any other
vertex of the form \(\phi(x)\). Since \(\Phi(e)\) is connected, it
contains a path from \(\phi(u)\) to \(\phi(v)\). This path passes
through no other image, and it starts and ends with the two edges just
described, so that these paths form an ordered comparison from \(G_i\)
to \(G_j\).
\end{proof}

\subsection{Stubs}
The fifth lemma removes vertices of unbounded degree by replacing them
with vertices of degree one. We start from a set \(X\) of unmarked
vertices of a decorated graph \(G\), each with a \emph{name} from a
finite set, different vertices having different names. To \emph{split
off} \(X\) is to delete the vertices of \(X\) and to give every edge that
had an end \(x\in X\) a new end of degree one in its place, which we call
a \emph{stub} of \(x\) and label by the name of \(x\). We write
\(G\splitoff X\) for the result. The names are compared by equality and
are not comparable with other labels. The stubs are unmarked, and all
vertices outside \(X\) keep their degrees, labels, marks and orders. An
edge between two vertices of \(X\) becomes a component with two stubs.

\begin{lemma}\label{lem:stubs}
Let \(X\) and \(X'\) be sets of unmarked vertices of decorated graphs
\(H\) and \(G\), and let \(\xi\colon X\to X'\) be a bijection that
preserves names and does not lower labels. Then every ordered comparison
\(\psi\) from \(H\splitoff X\) to \(G\splitoff X'\) gives an ordered
comparison from \(H\) to \(G\). Its vertex map is \(\psi\) outside \(X\)
and \(\xi\) on \(X\), and its routes are those of \(\psi\), in which every
stub is read as the vertex it stands for.
\end{lemma}

\begin{proof}
By the labels, \(\psi\) sends the stubs of \(x\) to stubs of \(\xi(x)\)
and all other vertices to vertices of \(G\) outside \(X'\). A stub has
degree one, so it lies on a route only as an end, and only on the route
of an edge at a stub. When we read the stubs as vertices of \(X'\), the
routes therefore become paths in \(G\) between the images of the ends of
their edges, and their interior vertices are neither in \(X'\) nor images
under \(\psi\). The routes remain pairwise edge-disjoint, since the edges
of \(G\) correspond to those of \(G\splitoff X'\). The conditions on
labels hold by assumption, and those on marks are inherited, because the
marked vertices lie outside \(X\) and \(X'\) and keep all their edges and
their orders.
\end{proof}

\section{Gluing along cuts of \texorpdfstring{\(k\)}{k} edges}\label{sec:tree}

In this section we prove Proposition~\ref{prop:descent}. Besides \(t\)
and the threshold \(h\ge8w\), which are fixed as in
Section~\ref{sec:fixed}, we fix \(k\) with \(1\le k<h\) and assume that
\(\G^{k+1}\) has the ordered well-quasi-ordering property. The proof has three parts: a lemma that
glues comparisons along cuts of \(k\) edges, a class of rooted graphs
that can be cut into smaller graphs of the same class, and the minimal
bad sequence argument for this class.

\subsection{Ports and the gluing lemma}
To \emph{consolidate} a set of vertices of a graph is to identify them to
one vertex and to delete the loops that arise, while the remaining edges
keep their identity. We apply this to a set \(Y\) of vertices of a
decorated graph \(G\) with exactly \(k\) edges in \(\delta_G(Y)\),
numbered from \(1\) to \(k\). We write \(G/Y\) for the graph obtained by
consolidating \(Y\) to a vertex, the \emph{port} of \(Y\).
The \emph{limb} \(\limb GY\) is obtained by consolidating
\(V(G)\setminus Y\) instead, to a port that we call the \emph{root} of
the limb. The edges at either port are the edges of \(\delta_G(Y)\).

In both graphs the port is marked and carries the given order, which is
possible because its degree \(k\) is less than \(h\). The other vertices
keep their labels, marks and orders, and we specify the label of a port
where it is needed. For a family \(\Y\) of pairwise disjoint sets of this
kind we write \(G/\Y\) for the graph in which each of them is
consolidated to its port.

The gluing lemma starts from a comparison between two graphs of the form
\(G/\Y\) and from comparisons between the limbs of the sets whose ports
correspond, and it combines them into a comparison of the two whole
graphs. A set of the larger graph whose port is not an image has no limb
to be compared with. For such a set the lemma asks for paths that lead a
route through the set.

\begin{lemma}\label{lem:glue}
Let \(G\) and \(G'\) be decorated graphs with families \(\Y\) and \(\Y'\)
of pairwise disjoint sets of vertices, each with exactly \(k\) boundary
edges in a fixed order. We write \(Y_c\) for the members of \(\Y\) and
\(Y'_d\) for those of \(\Y'\). Suppose that the ports can be labelled, separately in each of the graphs
below, such that all three of the following statements hold.
\begin{enumerate}
\item There is an ordered comparison \(\phi\) from \(G/\Y\) to \(G'/\Y'\)
that sends the port of each \(Y_c\) to the port of some \(Y'_{\pi(c)}\)
and no other vertex to a port.
\item For every \(c\) there is an ordered comparison \(\phi_c\) from
\(\limb G{Y_c}\) to \(\limb{G'}{Y'_{\pi(c)}}\) that sends the root to the
root.
\item Every \(Y'_d\) that is not of the form \(Y'_{\pi(c)}\) contains a
vertex \(g\) and pairwise edge-disjoint paths \(R_e\) of \(G'\) inside
\(Y'_d\), one for each \(e\in\delta_{G'}(Y'_d)\), from the end of \(e\)
in \(Y'_d\) to \(g\).
\end{enumerate}
Then there is an ordered comparison from \(G\) to \(G'\) whose vertex map
is \(\phi\) outside the sets \(Y_c\) and coincides with \(\phi_c\) on each
set \(Y_c\).
\end{lemma}

\begin{proof}
We call \(Y'_d\) \emph{matched} if it is of the form \(Y'_{\pi(c)}\). The
map \(\pi\) is injective, because \(\phi\) is. The vertex map of the
lemma sends the vertices outside the sets \(Y_c\) to vertices outside the
sets \(Y'_d\) and each \(Y_c\) into \(Y'_{\pi(c)}\), so it is injective
as well.

An edge of \(G\) inside some \(Y_c\) keeps its route under \(\phi_c\).
This route avoids the root of the limb, which is the image of the root
and not of an end of the edge, and so it lies inside \(Y'_{\pi(c)}\).
Every other edge \(f\) of \(G\) is an edge of \(G/\Y\), and we start from
its route under \(\phi\), a path of \(G'/\Y'\), which we change in two
ways.

First, the path may pass through the port of some \(Y'_d\), entering by
an edge \(e\) and leaving by an edge \(e'\). This set is unmatched,
because the port of a matched set is an image under \(\phi\). We keep
both edges and replace the port between them by \(R_e\) followed by
\(R_{e'}\) backwards.

Secondly, \(f\) may have an end \(x\) in some \(Y_c\). Then \(f\) has a
position \(\ell\) in \(\delta_G(Y_c)\), and its route under \(\phi\)
reaches the port of \(Y'_{\pi(c)}\) by the edge \(e'\) at position
\(\ell\) there. In the limb, \(f\) is the \(\ell\)th edge at the root, so
its route under \(\phi_c\) leaves the root by the same edge \(e'\) and
leads to \(\phi_c(x)\). We remove the root and \(e'\) from this route and
attach the rest, which lies inside \(Y'_{\pi(c)}\), at the end of \(e'\)
in \(Y'_{\pi(c)}\). An edge \(f\) between two of the sets \(Y_c\) joins
two ports of \(G/\Y\). Its route under \(\phi\) leads from one matched
port to another, possibly along a single edge, and we extend it in this
way at both ends.

The resulting trails are pairwise edge-disjoint. Indeed, the two
changes keep every edge of a route of \(\phi\) and add no edge of
\(G'/\Y'\), and the routes of \(\phi\) are edge-disjoint.
Inside an unmatched set the trails use the paths \(R_e\), one for each
boundary edge on a route of \(\phi\). Inside a matched set
\(Y'_{\pi(c)}\) they use routes of \(\phi_c\) alone, some
without their first edge.

It remains to locate the images. The routes of \(\phi\) avoid the images
under \(\phi\) in their interior, and in particular they do not pass
through the port of a matched set. An unmatched set contains no image.
In a matched set, the route of an edge inside \(Y_c\) meets the images
only at its ends, and the part of another trail that comes from a route
of \(\phi_c\) meets them only in its last vertex \(\phi_c(x)\). Hence
every trail meets the images only at its two ends, once each, and
contains a route. The first and last edges of the trails are first and
last edges of routes of \(\phi\) or of some \(\phi_c\), so the conditions
on labels, marks and orders hold.
\end{proof}

\subsection{Planted graphs}
A \emph{planted graph} is a decorated graph \(G\in\G\) with a marked
vertex \(r\) of degree \(k\), its \emph{root}, such that the root and the
high vertices of \(G\) are pairwise \(k\)-edge-connected. A \emph{rooted
comparison} between planted graphs is an ordered comparison that sends
the root to the root. A \emph{limb set} of \(G\) is a set \(Y\) of
vertices that contains a high vertex and not the root, with
\(|\delta_G(Y)|=k\) and with a vertex other than the root outside it.

The limb of a limb set is again a planted graph, and one family of
\(k\) edge-disjoint paths from the root to a high vertex of the limb set
does three things at once (Figure~\ref{fig:planted}). It numbers the cut,
it immerses the limb in the graph, and it supplies the paths that
Lemma~\ref{lem:glue} needs for a set that is not matched. The second of
these is the instance we need of Wollan's lemma on
cuts~\cite[Lemma~3]{wollan}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
\draw[rounded corners=6pt,fill=black!6,draw=black!45] (-0.6,-1.0) rectangle (3.0,1.0);
\node at (1.2,1.3) {\small $V(G)\setminus Y$};
\coordinate (r) at (0,0);
\coordinate (c) at (4.2,0);
\draw (r) -- (1.2,0.6) to[out=0,in=180] (3.0,0) -- (c);
\draw (r) -- (1.2,0) to[out=0,in=180] (3.0,0.6) -- (c);
\draw (r) -- (1.2,-0.6) -- (3.0,-0.6) -- (c);
\fill (r) circle (2pt) node[left=3pt] {$r$};
\draw[fill=white] (c) circle (2.4pt);
\node at (0.52,0.5) {\scriptsize 1};
\node at (0.62,0.13) {\scriptsize 2};
\node at (0.52,-0.5) {\scriptsize 3};
\node at (3.68,0.5) {\scriptsize 2};
\node at (3.58,0.13) {\scriptsize 1};
\node at (3.68,-0.5) {\scriptsize 3};
\end{scope}
\begin{scope}[xshift=6.6cm]
\draw[rounded corners=6pt,fill=black!6,draw=black!45] (1.2,-1.0) rectangle (3.7,1.0);
\node at (2.45,1.3) {\small $Y$};
\coordinate (rc) at (0,0);
\coordinate (g) at (3.1,0);
\draw (rc) -- (1.2,0.6) to[out=0,in=150] (g);
\draw (rc) -- (1.2,0) -- (g);
\draw (rc) -- (1.2,-0.6) to[out=0,in=-150] (g);
\draw[fill=white] (rc) circle (2.4pt);
\fill (g) circle (2pt) node[right=3pt] {$g$};
\node at (0.52,0.5) {\scriptsize 2};
\node at (0.62,0.13) {\scriptsize 1};
\node at (0.52,-0.5) {\scriptsize 3};
\end{scope}
\end{tikzpicture}
\caption{Left: the graph \(G/Y\) for a limb set \(Y\) of a planted graph
\(G\) with root \(r\), where the open circle is the port. Three
edge-disjoint paths carry the order at \(r\) to the cut. Right: the limb
\(\limb GY\), whose root has the same cut edges in the transported order.
Three edge-disjoint paths lead on from the cut to a high vertex \(g\) of
\(Y\). The limb will later label the port.}
\label{fig:planted}
\end{figure}

\begin{lemma}\label{lem:limb}
Let \(Y\) be a limb set of a planted graph \(G\) with root \(r\), and let
\(g\) be a high vertex in \(Y\). Then \(\delta_G(Y)\) can be numbered such
that the following hold, where the root of the limb receives the label of
the root \(r\).
\begin{enumerate}
\item The limb \(\limb GY\) is a planted graph with fewer vertices than
\(G\), and there is a rooted comparison from \(\limb GY\) to \(G\).
\item There are pairwise edge-disjoint paths inside \(Y\) from the ends
of the edges of \(\delta_G(Y)\) to \(g\), one for each edge.
\end{enumerate}
\end{lemma}

\begin{proof}
Since \(r\) and \(g\) are \(k\)-edge-connected, \(k\) pairwise
edge-disjoint paths lead from \(r\) to \(g\). Each of them contains an
edge of \(\delta_G(Y)\), so each contains exactly one, and every edge
\(e\) of \(\delta_G(Y)\) lies on exactly one of the paths, which we call
\(P_e\). The part of \(P_e\) before \(e\) runs outside \(Y\) and the part
after \(e\) inside \(Y\). The parts after the edges \(e\) are the paths
of the second statement. The paths \(P_e\) use all \(k\) edges at \(r\),
and we give \(e\) the position that the first edge of \(P_e\) has in the
order at \(r\).

For the comparison of the first statement we take the identity on \(Y\)
and send the root of the limb to \(r\). An edge inside \(Y\) is its own
route, and the route of \(e\in\delta_G(Y)\) is the part of \(P_e\) from
\(r\) up to and including \(e\). These routes are pairwise edge-disjoint,
they meet \(Y\cup\{r\}\) only at their ends, and at the root they respect
the order by the choice of the numbering.

By Lemma~\ref{lem:compose} the limb has no strong immersion of \(K_t\).
It is connected, and it has fewer vertices than \(G\), since at least two
vertices were consolidated. The vertices of \(Y\) have the same degrees
in the limb as in \(G\), and its root has degree \(k<h\), so the high
vertices of the limb are those of \(G\) in \(Y\). A set of vertices of
the limb that avoids its root has the same boundary in \(G\), where it
avoids \(r\). A set that separates two of the vertices in question in
the limb by fewer than \(k\) edges would therefore separate two of the
corresponding vertices in \(G\), with \(r\) in place of the root of the
limb. Hence the limb is a planted graph.
\end{proof}

The next lemma cuts a planted graph into limbs and a graph to which the
assumption of this section applies. It chooses the limb sets with the
largest union, because a family that is merely maximal under inclusion
would not do. For \(k=1\), we take a path with the vertices \(r,u,v,w\)
in this order and with the root \(r\), and we add enough pendant edges at
\(u\), \(v\) and \(w\) to make these three vertices high. The vertex
\(w\) and its pendant neighbours form a limb set that meets every other
limb set, but after we consolidate it a single edge still separates the
high vertices \(u\) and \(v\). The limb set that contains \(v\) and its
pendant neighbours as well leaves \(u\) as the only high vertex.

\begin{lemma}\label{lem:torso}
Every planted graph \(G\) has a family \(\Y\) of pairwise disjoint limb
sets such that \(G/\Y\) belongs to \(\G^{k+1}\), where the boundaries are
numbered as in Lemma~\ref{lem:limb}.
\end{lemma}

\begin{proof}
We choose a family \(\Y\) of pairwise disjoint limb sets, possibly empty,
whose union has as many vertices as possible. The graph \(G/\Y\) is
connected and loopless. It has a strong immersion in \(G\), which is the
identity outside the limb sets, sends each port to a high vertex \(g\) of
its limb set, and extends every edge at a port by the path of
Lemma~\ref{lem:limb} that leads from its end to \(g\). Hence
\(G/\Y\in\G\). The ports and the root have degree \(k<h\), and the other
vertices have the same degree as in \(G\), so the high vertices of
\(G/\Y\) are the high vertices of \(G\) that lie outside the limb sets.

Suppose that two of these are separated in \(G/\Y\) by a set with at
most \(k\) boundary edges. Passing to the complement if necessary, we
may assume that the set does not contain the root, and we replace every
port in it by its limb set. We obtain a set \(Z\) of vertices of \(G\)
with the same boundary, which contains one of the two high vertices and
neither the other nor the root. These two vertices are
\(k\)-edge-connected in \(G\), so \(|\delta_G(Z)|=k\), and \(Z\) is a limb
set. It contains every member of \(\Y\) that it meets. Replacing these
members by \(Z\) gives a family with a larger union, since \(Z\) contains
a high vertex outside all limb sets of \(\Y\). This contradicts the
choice of \(\Y\).
\end{proof}

\subsection{The minimal bad sequence of planted graphs}
The proof of the next proposition follows the minimal bad sequence
method in the rooted form that Andreae gave it for strong
immersion~\cite[pp.~296--297]{andreae86}, with the limbs as the smaller
rooted graphs.

\begin{proposition}\label{prop:planted}
For every well-quasi-order \(Q\), the planted graphs with labels in \(Q\)
are well-quasi-ordered by rooted comparison.
\end{proposition}

\begin{proof}
Rooted comparisons compose, so they define a quasi-order. We measure a
planted graph by its number of vertices. For every planted graph \(G\) we
fix a family \(\Y\) as in Lemma~\ref{lem:torso}, and we let the children
of \(G\) be the limbs \(\limb GY\) with \(Y\in\Y\). By
Lemma~\ref{lem:limb} they are smaller planted graphs with a rooted
comparison to \(G\). Suppose that the proposition fails, and let
\(G_1,G_2,\ldots\) be a bad sequence as in Lemma~\ref{lem:minimal}, with
families \(\Y_i\), so that the children of its terms form a
well-quasi-order \(\mathcal S\).

We decorate the graph \(G_i/\Y_i\) as follows. The port of
\(Y\in\Y_i\) is labelled by the child \(\limb{G_i}Y\), an element of
\(\mathcal S\). The other vertices keep their labels in \(Q\), with a
tag that distinguishes the root of \(G_i\) from the rest. The labels thus
come from a disjoint union of well-quasi-orders. Since the graphs
\(G_i/\Y_i\) belong to \(\G^{k+1}\), there are \(i<j\) and an ordered
comparison \(\phi\) from \(G_i/\Y_i\) to \(G_j/\Y_j\). It sends the root
to the root, and it sends the port of each \(Y\in\Y_i\) to the port of
some \(Y'\in\Y_j\) for which there is a rooted comparison from
\(\limb{G_i}Y\) to \(\limb{G_j}{Y'}\). By the labels it sends no vertex
that is not a port to a port.

These are the first two hypotheses of Lemma~\ref{lem:glue}, and the
third holds for every member of \(\Y_j\) by Lemma~\ref{lem:limb}. The
lemma yields an ordered comparison from \(G_i\) to \(G_j\) that agrees
with \(\phi\) on the root, which contradicts the choice of a bad
sequence.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:descent}]
Let \(G_1,G_2,\ldots\) be decorated graphs from \(\G^k\) with labels in
\(Q\). If infinitely many of them belong to \(\G^{k+1}\), we are done by
the assumption of this section. Otherwise we discard those that do. Each
remaining graph \(G\) then has two high vertices \(u\) and \(v\) and a
set \(Y\) with \(u\in Y\), \(v\notin Y\) and \(|\delta_G(Y)|=k\). We number
\(\delta_G(Y)\) arbitrarily and give both ports a new label, the same in
every graph.

We claim that \(G/Y\) and \(\limb GY\) are planted graphs, whose roots are
their ports. Both are connected, and as in the proof of
Lemma~\ref{lem:limb} the \(k\) pairwise edge-disjoint paths from \(u\) to
\(v\) give strong immersions of both in \(G\), which send the port to
\(u\) or to \(v\). The port has degree \(k<h\), and the high vertices are
those of \(G\) on the side that is kept. A set that separates two high
vertices, or the port from a high vertex, by fewer than \(k\) edges would
separate two high vertices of \(G\), with \(u\) or \(v\) in place of the
port, which proves the claim.

By Proposition~\ref{prop:planted} the pairs of planted graphs are
well-quasi-ordered, so there are \(i<j\) with rooted comparisons from
\(G_i/Y_i\) to \(G_j/Y_j\) and from \(\limb{G_i}{Y_i}\) to
\(\limb{G_j}{Y_j}\). These are the hypotheses of
Lemma~\ref{lem:glue} for the families \(\{Y_i\}\) and \(\{Y_j\}\), in
which no set is unmatched. The lemma gives an ordered comparison from
\(G_i\) to \(G_j\).
\end{proof}

The proof uses only one property of the marks: a port, which has
degree \(k\), may be marked. It therefore gives the same implication when marks are
allowed on the vertices of degree at most \(m\) instead of on the low
vertices, for every fixed \(m\ge k\).

\section{Reduction to a line of sites}\label{sec:reduction}

In this section and the next we prove Proposition~\ref{prop:base}. The
constants \(a,w,p\) and \(b=2w\) and the threshold \(h\ge8w\) are those
of Table~\ref{tab:constants}. Most of the work concerns a class of graphs
that is defined without reference to immersions. We first state the theorem for this class, then derive
Proposition~\ref{prop:base} from it and from Theorem~\ref{thm:dw}, and
prove it in Section~\ref{sec:line}. The reduction shows
where the two defining properties of the class come from.

\subsection{Lines of sites}
A \emph{line of sites} in a loopless graph \(J\) is an ordering
\(x_1,\ldots,x_n\) of its high vertices, with \(n\ge2\), that has the
following two properties. We call the \(x_i\) the \emph{sites}.
\begin{enumerate}
\item[(S1)] For \(1<i<n\), some set of vertices of \(J-x_i\) contains
\(x_1,\ldots,x_{i-1}\) and none of \(x_{i+1},\ldots,x_n\), and has fewer
than \(w\) boundary edges in \(J-x_i\).
\item[(S2)] For \(1\le i<n\), every set \(U\) of vertices of \(J\) that
contains \(x_1,\ldots,x_i\) and none of \(x_{i+1},\ldots,x_n\) has
\(|\delta_J(U)|\ge b\).
\end{enumerate}
We write \(\J\) for the class of loopless graphs that have a line of
sites. In such a graph few edges pass by each site, by~(S1), while many
edges lead from every initial part of the line to the rest, by~(S2). If
we set the threshold aside and regard the three vertices of the chain of
Figure~\ref{fig:toy} as sites, then both properties hold for \(w=2\) and
\(b=4\): one edge passes
by \(x_2\), and five edges leave each of the two sets \(\{x_1\}\) and
\(\{x_1,x_2\}\).

\begin{theorem}\label{thm:line}
For all integers \(w\ge1\) and \(h\ge8w\), and with \(b=2w\), the class
\(\J\) has the ordered well-quasi-ordering property for the threshold
\(h\).
\end{theorem}

\subsection{The structural input}\label{sec:dw}
We state the theorem of Dvo\v{r}\'ak and Wollan for the excluded graph
\(K_t\) and with its definitions written out. In their terms, the
vertices \(x_i\) and the sets \(D_i\) below form a path-like
decomposition of \(G-A\) of width less than \(w\), in which the
neighbourhood of every vertex of \(A\) is \(p\)-bounded.

\begin{theorem}[{\cite[Theorem~5]{dw}}]\label{thm:dw}
For every \(t\ge3\) there are integers \(a,w,p\ge1\) with the following
property. Let \(G\) be a graph with no strong immersion of \(K_t\), and
let \(W\) be a set of vertices that are pairwise \(w\)-edge-connected in
\(G\). Then there are a set \(A\subseteq W\) with \(|A|\le a\), an
ordering \(x_1,\ldots,x_n\) of \(W\setminus A\) and a partition of
\(V(G)\setminus W\) into possibly empty sets \(D_0,\ldots,D_n\) such that
the following hold, where
\(M_i=\{x_1,\ldots,x_{i-1}\}\cup D_0\cup\cdots\cup D_{i-1}\).
\begin{enumerate}
\item For \(1\le i\le n\), fewer than \(w\) edges of \(G-A-x_i\) have
exactly one end in \(M_i\).
\item For every vertex of \(A\), its neighbours in \(G-A\) lie in at most
\(p\) of the sets \(\{x_1\},\ldots,\{x_n\},D_0,\ldots,D_n\).
\end{enumerate}
\end{theorem}

The first property bounds the number of edges that pass by a vertex
\(x_i\), as~(S1) does. The theorem gives no lower bound for the cuts
across the line, which~(S2) requires. For these we use the connectivity
of \(W\) in \(G\), which controls all but a bounded number of places. In
the situation of the theorem, with \(n\ge2\), we call an index \(i\) with
\(1\le i<n\) \emph{weak} if \(G-A\) has a set \(U\) of vertices that
contains \(x_1,\ldots,x_i\) and none of \(x_{i+1},\ldots,x_n\), with
fewer than \(b\) boundary edges in \(G-A\).

\begin{lemma}\label{lem:weak}
If the vertices of \(W\) are pairwise \(h\)-edge-connected in \(G\), then
at most \(2ap+1\) of the indices \(i\) with \(1\le i<n\) are weak.
\end{lemma}

\begin{proof}
For a weak index \(i\), with a set \(U\) as in the definition, we
consider a set between \(M_i\cup\{x_i\}\) and \(M_{i+1}\), namely
\[
 Z_i=(U\cap M_{i+1})\cup M_i\cup\{x_i\}.
\]

We
claim that \(Z_i\) has fewer than \(b+2w=4w\) boundary edges in \(G-A\).
To see this, we take such an edge, with an end \(u\) in \(Z_i\) and the
other end \(v\) outside \(Z_i\). If \(u\in M_i\), then the edge is one of
the fewer than \(w\) edges of \(G-A-x_i\) with exactly one end in \(M_i\),
because \(v\) is neither \(x_i\) nor a vertex of \(M_i\). Otherwise \(u\)
lies in \(U\cap M_{i+1}\), which contains \(x_i\). If now \(v\notin U\),
then the edge is one of the fewer than \(b\) boundary edges of \(U\). If
\(v\in U\), then \(v\) lies outside \(M_{i+1}\), since
\(U\cap M_{i+1}\subseteq Z_i\), and \(v\ne x_{i+1}\), since
\(x_{i+1}\notin U\). The edge is then one of the fewer than \(w\) edges
of \(G-A-x_{i+1}\) with exactly one end in \(M_{i+1}\).

For weak indices \(i<j\) we have
\(Z_i\subseteq M_{i+1}\subseteq M_j\cup\{x_j\}\subseteq Z_j\). The set
\(Z_j\setminus Z_i\) contains \(x_{i+1}\) and not \(x_i\). Each of its
boundary edges in \(G-A\) is a boundary edge of \(Z_i\) or of \(Z_j\), so
it has fewer than \(4w+4w=8w\le h\) of them. Since \(x_i\) and
\(x_{i+1}\) are \(h\)-edge-connected in \(G\), some vertex of
\(Z_j\setminus Z_i\) has a neighbour in \(A\). The set
\(Z_j\setminus Z_i\) is contained in
\(M_{j+1}\setminus(M_i\cup\{x_i\})\), so this vertex lies in one of the
sets
\[
  D_i,\ \{x_{i+1}\},\ D_{i+1},\ \ldots,\ \{x_j\},\ D_j .
\]

By the second property in Theorem~\ref{thm:dw}, at most \(ap\) of the
sets \(\{x_1\},\ldots,\{x_n\},D_0,\ldots,D_n\) contain a neighbour of a
vertex of \(A\). For two successive weak indices \(i<j\) the list above
contains one of them. The lists of different pairs of this kind are
disjoint, except that the last set \(D_j\) of one list is the first set
of the next. Each set therefore occurs in at most two lists, and there
are at most \(2ap\) such pairs.
\end{proof}

\subsection{Padding, and the proof of Proposition~\ref{prop:base}}
We now turn a decorated graph \(G\) of \(\G^h\) into a graph with a line
of sites. Its set \(W\) of high vertices is
pairwise \(h\)-edge-connected and \(h\ge w\), so Theorem~\ref{thm:dw}
provides the set \(A\), the vertices \(x_1,\ldots,x_n\) and the sets
\(D_0,\ldots,D_n\), which we fix for \(G\). The vertices of \(A\)
are high and hence unmarked, and we give them different names. When
\(n\ge2\), we obtain the \emph{padded graph} of \(G\) in two steps. We split off \(A\), and
for every weak index \(i\) we add \(b\) new unmarked vertices of degree two, each
joined to \(x_i\) and to \(x_{i+1}\), with a new label \emph{added} that
is comparable only with itself.

\begin{lemma}\label{lem:padding}
The vertices \(x_1,\ldots,x_n\) form a line of sites in the padded graph
\(J\) of \(G\).\keepwithnext
\end{lemma}

\begin{proof}
The \(x_i\) are high in \(J\), and all other vertices are low,
since only the \(x_i\) gain edges, the vertices outside \(W\) are low in
\(G\), and stubs and added vertices have degree at most two.

For~(S1) we extend \(M_i\) by the stubs and the added vertices that have
a neighbour in \(M_i\). A stub has one neighbour, and an added vertex has
two neighbours, which are successive sites. In \(J-x_i\) no edge at a
stub or at an added vertex therefore has exactly one end in the extended
set, and~(S1) follows from the first property in Theorem~\ref{thm:dw}.

For~(S2), let \(U\) be a set of vertices of \(J\) as in that condition.
If \(i\) is not weak, then at least \(b\) edges of \(G-A\) have exactly
one end in \(U\), and these are edges of \(J\). If \(i\) is weak, then
each of the \(b\) added vertices between \(x_i\) and \(x_{i+1}\) has an
edge with exactly one end in \(U\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:base}]
Let \(G_1,G_2,\ldots\) be decorated graphs from \(\G^h\) with labels in
\(Q\). For each of them we fix \(A\), the vertices \(x_1,\ldots,x_n\) and
the sets \(D_0,\ldots,D_n\) as above. Passing to a subsequence, we may
assume that either \(n\le1\) in all the graphs or \(n\ge2\) in all of
them.

If \(n\le1\), then every graph of the sequence has at
most \(a+1\) high vertices, and we may assume that their number is the
same in all the graphs. We name the high vertices of each graph by
numbers. Finite products of well-quasi-orders are well-quasi-orders, so
we may also assume that the labels of the vertices with a given name do
not decrease along the sequence. We split off the high vertices, which
are unmarked. The resulting graphs have maximum degree below \(h\),
so Lemma~\ref{lem:bounded} gives an ordered comparison between two of
them, which Lemma~\ref{lem:stubs} turns into an ordered comparison from
one graph of the sequence to a later one.

If \(n\ge2\), then by Lemma~\ref{lem:weak} we may assume that
all the graphs have the same number of weak indices and the same number
of vertices in \(A\). We name these vertices by numbers and assume, as
before, that the labels of the vertices of \(A\) with a given name do not
decrease along the sequence. By
Lemma~\ref{lem:padding} the padded graphs belong to \(\J\), and by
Theorem~\ref{thm:line} there is an ordered comparison from the padded
graph \(J\) of some term \(G_i\) to the padded graph \(J^*\) of a later
term \(G_j\).

This comparison sends added vertices to added vertices, and since both
graphs have equally many of them, every added vertex of \(J^*\) is an
image. The routes of the edges that are not incident with added vertices
therefore avoid the added vertices of \(J^*\). When we delete the added
vertices from both graphs, we thus keep an ordered comparison from
\(G_i\) to \(G_j\), each with its set \(A\) split off. Marked vertices are not affected, because added vertices
are adjacent only to sites. By Lemma~\ref{lem:stubs} we obtain an ordered
comparison from \(G_i\) to \(G_j\).
\end{proof}

\section{Comparing graphs along a line of sites}\label{sec:line}

In this section we prove Theorem~\ref{thm:line}. We fix integers
\(w\ge1\) and \(h\ge8w\), put \(b=2w\), and let \(J\) be a decorated
graph with a line of sites \(x_1,\ldots,x_n\) for these parameters. Its
sites are high and hence unmarked, and all its other vertices are low. We
cut \(J\) into bands between successive sites, find in every band a
family of paths through every edge that passes by a site, colour these
families consistently along the line, and cut the bands into pieces of
bounded degree. Table~\ref{tab:objects} lists the objects that we attach
to \(J\). From Section~\ref{sec:pieces} on, \(J^*\) is a second graph of
this kind, whose objects we mark with a star.

\begin{table}[htbp]
\centering
\caption{The objects of Section~\ref{sec:line}, for a graph \(J\) with
sites \(x_1,\ldots,x_n\).}\label{tab:objects}
\begin{tabular}{@{}ll@{}}
\toprule
Object & Meaning \\
\midrule
shore \(L_i\) & a narrowest set between the earlier and the later sites in \(J-x_i\) \\
bag \(B_i\) & the vertices between \(x_i\) and \(x_{i+1}\), that is, \(L_{i+1}\setminus(L_i\cup\{x_i\})\) \\
wire & a subdivision vertex on an edge that bypasses a site \\
boundary \(\bd_i\) & the site \(x_i\) and its wires \\
band \(J'_i\) & the subgraph of the subdivided graph \(J'\) on \(\bd_i\cup B_i\cup\bd_{i+1}\) \\
band cut \(K_i\) & a minimum cut of the band, with \(c_i\) edges and sides \(S_i\) and \(T_i\) \\
packing \(\mathcal P_i\) & \(c_i\) edge-disjoint paths across the band, every wire an end \\
colours \(1,\ldots,b\) & on \(b\) paths of each packing; the other paths are ordinary \\
pieces of \(J'_i\) & the band and its two sides, with stubs for the sites and the cut edges \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Shores, bands and wires}\label{sec:layout}
We first cut the line at each site, along a narrowest set of edges that
pass by the site. For \(1<i<n\), a \emph{shore} at \(x_i\) is a set \(Z\)
of vertices of \(J-x_i\) that contains \(x_1,\ldots,x_{i-1}\) and none of
\(x_{i+1},\ldots,x_n\), and its \emph{cost} \(s_i(Z)\) is the number of
edges of \(J-x_i\) with exactly one end in \(Z\). We choose \(L_i\) as a
shore at \(x_i\) of least cost and, among these, with as few vertices as
possible, so that \(s_i(L_i)<w\) by~(S1). At the two ends of the line we
put \(L_1=\varnothing\) and \(L_n=V(J)\setminus\{x_n\}\). Dvo\v{r}\'ak and
Wollan choose their separators in this way in the proof
of~\cite[Theorem~5]{dw}, and the next lemma contains the case of
consecutive indices of Claim~3 of that proof, whose uncrossing argument
we repeat for our sets.

\begin{lemma}\label{lem:shores}
We have \(L_i\cup\{x_i\}\subseteq L_{i+1}\) for \(1\le i<n\).\keepwithnext
\end{lemma}

\begin{proof}\postdisplaypenalty=10000\relax
The vertex \(x_i\) lies in \(L_{i+1}\) by the definitions, which also
give the inclusion for \(i=1\) and for \(i=n-1\). For \(2\le i\le n-2\)
we write \(Z=L_i\), \(Z'=L_{i+1}\) and \(F=Z\setminus Z'\). With
\(e(X,X')\) for the number of edges of \(J\) between two disjoint sets
\(X\) and \(X'\), counting the edges of each kind gives
\[
 s_i(Z)+s_{i+1}(Z')-s_i(Z\cap Z')-s_{i+1}(Z\cup Z')
 =2\,e\bigl(F,Z'\setminus(Z\cup\{x_i\})\bigr)+e(F,\{x_i\})+e(F,\{x_{i+1}\}).
\]
The right side is not negative. The set \(Z\cap Z'\) is a shore at
\(x_i\) and \(Z\cup Z'\) is a shore at \(x_{i+1}\), so neither has a
smaller cost than \(Z\) or \(Z'\), respectively. Hence
\(s_i(Z\cap Z')=s_i(Z)\), and \(Z\cap Z'=Z\), because \(Z\) has the
fewest vertices among the shores at \(x_i\) of least cost.
\end{proof}

The \emph{bags} are the sets \(B_i=L_{i+1}\setminus(L_i\cup\{x_i\})\) for
\(1\le i<n\), some of which may be empty. They depend on the shores, chosen of least cost for the sake of
Lemma~\ref{lem:packing}, and in a padded graph they need not come from
the sets \(D_i\) of Theorem~\ref{thm:dw}. By the lemma, the bags and the
sites partition \(V(J)\) into \emph{parts}, and \(L_i\) is the union of
the parts before \(\{x_i\}\) in the order
\[
 \{x_1\},\ B_1,\ \{x_2\},\ B_2,\ \ldots,\ B_{n-1},\ \{x_n\}.
\]

We say
that an edge of \(J\) \emph{bypasses} the site \(x_i\) if its ends lie in
parts on different sides of \(\{x_i\}\), that is, if it has one end in
\(L_i\) and the other outside \(L_i\cup\{x_i\}\). Exactly \(s_i(L_i)\)
edges bypass \(x_i\) when \(1<i<n\), and no edge bypasses \(x_1\) or
\(x_n\). The sites that a given edge bypasses are consecutive.

We subdivide every edge of \(J\) once for each site that it bypasses, and
we assign the new vertices on the edge to these sites in their order
along the line. We write \(J'\) for the resulting graph, and we call the
new vertices \emph{wires} and the edges of \(J'\) that arise from an edge
of \(J\) the \emph{segments} of that edge. The
\emph{boundary} \(\bd_i\) consists of \(x_i\) and its wires, of which
there are fewer than \(w\), and for \(1\le i<n\) the \emph{band} \(J'_i\)
is the subgraph of \(J'\) induced on \(\bd_i\cup B_i\cup\bd_{i+1}\)
(Figure~\ref{fig:bands}). In Figure~\ref{fig:toy} the wire \(y\) forms
the boundary \(\bd_2\) together with \(x_2\), and each of the two bands
consists of four parallel edges and one edge at \(y\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[rounded corners=6pt,fill=black!6,draw=black!45] (0.8,-0.75) rectangle (3.2,0.75);
\draw[rounded corners=6pt,fill=black!6,draw=black!45] (4.8,-0.75) rectangle (7.2,0.75);
\node at (2,-1.05) {\small $B_{i-1}$};
\node at (6,-1.05) {\small $B_i$};
\coordinate (u) at (2.7,0.3);
\coordinate (v) at (5.3,0.3);
\draw (u) to[out=45,in=180] (4,1.2) to[out=0,in=135] (v);
\fill (u) circle (1.3pt);
\fill (v) circle (1.3pt);
\draw (0,0) -- (1.2,0.3);
\draw (0,0) -- (1.2,-0.3);
\draw (4,0) -- (2.8,-0.35);
\draw (4,0) -- (2.8,-0.05);
\draw (4,0) -- (5.2,-0.35);
\draw (4,0) -- (5.2,-0.05);
\draw (8,0) -- (6.8,0.3);
\draw (8,0) -- (6.8,-0.3);
\foreach \x/\l in {0/{x_{i-1}},4/{x_i},8/{x_{i+1}}}{\fill (\x,0) circle (2pt);}
\node[below=4pt] at (0,0) {\small $x_{i-1}$};
\node[below=4pt] at (4,0) {\small $x_i$};
\node[below=4pt] at (8,0) {\small $x_{i+1}$};
\draw[fill=white] (4,1.2) circle (2pt);
\draw[dashed] (4,0.5) ellipse (0.42 and 1.2);
\node at (4,2.0) {\small $\bd_i$};
\draw[dashed] (6.15,-0.9) -- (6.15,1.45);
\node at (6.15,1.7) {\small $K_i$};
\node at (5.45,0.48) {\small $S_i$};
\node at (6.75,0.02) {\small $T_i$};
\draw[decorate,decoration={brace,mirror,amplitude=5pt}] (0,-1.45) -- (3.95,-1.45) node[midway,below=6pt]{\small $J'_{i-1}$};
\draw[decorate,decoration={brace,mirror,amplitude=5pt}] (4.05,-1.45) -- (8,-1.45) node[midway,below=6pt]{\small $J'_i$};
\begin{scope}[xshift=9.4cm,yshift=0.1cm,x=0.82cm,y=0.95cm]
\draw[rounded corners=6pt,fill=black!6,draw=black!45] (1.5,-1.0) rectangle (4.3,1.0);
\node at (2.9,-1.32) {\small $S_i\cap B_i$};
\coordinate (s) at (0,0.75);
\coordinate (x) at (0,-0.75);
\coordinate (t) at (5.9,0);
\foreach \a in {-34,0,34}{\draw (s) to[bend left=\a] (x);}
\draw[line width=1.3pt] (s) -- (1.5,0.82) to[out=0,in=180] (4.3,0.7) -- (t);
\draw[line width=1.3pt] (s) -- (1.5,0.5) to[out=0,in=180] (4.3,0.35) -- (t);
\foreach \y in {-0.35,-0.62,-0.89}{\draw (x) -- (1.5,\y);}
\foreach \y in {0,-0.35,-0.7}{\draw (4.3,\y) -- (t);}
\draw[dashed] (1.15,0.9) ellipse (1.5 and 0.55);
\fill (x) circle (2pt);
\draw[fill=white] (s) circle (2pt);
\draw[fill=white] (t) circle (2pt);
\node at (-0.68,0.88) {\small $\sigma$};
\node at (-0.45,-0.75) {\small $x_i$};
\node at (6.25,0) {\small $\tau$};
\node at (5.25,0.78) {\small $K_i$};
\end{scope}
\end{tikzpicture}
\caption{Left: two bands of \(J'\). The three large filled circles are sites,
and the shaded boxes are bags, drawn without their vertices and inner
edges except for the two ends of an edge that bypasses \(x_i\). The open
circle is the wire of \(x_i\) on this edge, and with \(x_i\) it forms the
boundary \(\bd_i\). The dashed
line is the band cut of \(J'_i\), with the two sides \(S_i\) and \(T_i\) of
the band. Right: the auxiliary graph in the proof of
Lemma~\ref{lem:packing} for \(m=2\) and \(c_i=5\), with three new edges
between \(\sigma\) and \(x_i\). These and both wire paths (thick) leave
every set that contains \(\sigma\) and neither \(x_i\) nor \(\tau\), such
as the dashed one. The two sketches are independent and omit the degree and cut-size bounds.}
\label{fig:bands}
\end{figure}

Every edge of \(J'\) lies in exactly one band. Indeed, an edge of \(J\)
that bypasses no site has both ends in \(B_i\cup\{x_i,x_{i+1}\}\) for
some \(i\), and the wires of a subdivided edge cut it into segments that
each lead from one boundary to the next or end in the bag between two
boundaries. In particular a wire of \(\bd_i\) has one edge in \(J'_{i-1}\)
and one in \(J'_i\), all edges at a vertex of \(B_i\) lie in \(J'_i\), no
edge joins two vertices of one boundary, and every edge of \(J\) has at
most one of its segments in any one band.

The next lemma shows that a cut across a band is as large as a cut
across the whole line, so that~(S2) applies to it.

\begin{lemma}\label{lem:capacity}
Let \(S\) be a set of vertices of the band \(J'_i\) that contains
\(\bd_i\) and is disjoint from \(\bd_{i+1}\). Then \(J\) has a set \(U\)
of vertices that contains \(x_1,\ldots,x_i\) and none of
\(x_{i+1},\ldots,x_n\) such that the edges of the band with exactly one
end in \(S\) are segments of the edges of \(\delta_J(U)\), one of each.
In particular at least \(b\) edges of the band have exactly one end in
\(S\).
\end{lemma}

\begin{proof}
Let \(U'\) consist of \(S\) and of the vertices of the bands before
\(J'_i\). An edge of an earlier band has both ends in \(U'\) and an edge
of a later band has none. Hence the edges of \(J'\) with exactly one end
in \(U'\) are the edges of the band \(J'_i\) with exactly one end in
\(S\). The segments of an edge of \(J\) form a path of \(J'\) between its
ends, and at most one of them lies in \(J'_i\). The edge therefore has a
segment with exactly one end in \(U'\) if and only if exactly one of its
ends lies in \(U=U'\cap V(J)=L_i\cup\{x_i\}\cup(S\cap B_i)\), and then it
has only one such segment. The set \(U\) contains \(x_1,\ldots,x_i\) and
no later site, so that \(|\delta_J(U)|\ge b\) by~(S2).
\end{proof}

We write \(c_i\) for the least number of edges of the band \(J'_i\) with
exactly one end in \(S\), over all sets \(S\) as in the lemma, so that
\(c_i\ge b\). We fix a set \(S_i\) for which this number is attained. We
call \(S_i\) the \emph{left side} of the band and its complement \(T_i\)
in the band the \emph{right side}, and the set \(K_i\) of the \(c_i\)
edges between the two sides is the \emph{band cut}. A \emph{crossing
path} of the band is a path in \(J'_i\) from a vertex of \(\bd_i\) to a
vertex of \(\bd_{i+1}\). By Menger's theorem, \(c_i\) is also the largest
number of pairwise edge-disjoint crossing paths.

\subsection{Paths through every wire}\label{sec:packing}
A maximum family of crossing paths uses every edge of the band cut, but
it need not use every wire. The next lemma provides a family that does.
Its proof uses that the wires of a boundary come from a minimum cut, so
that Menger's theorem links each of them to the next boundary.

\begin{lemma}\label{lem:packing}
The band \(J'_i\) has \(c_i\) pairwise edge-disjoint crossing paths, one
through each edge of \(K_i\), such that every wire of
\(\bd_i\cup\bd_{i+1}\) is an end of one of them. Each of these paths runs
in \(S_i\) before its edge of \(K_i\) and in \(T_i\) after it.
\end{lemma}

\begin{proof}
Let \(m\) be the number of wires of \(\bd_i\). We first find \(m\)
pairwise edge-disjoint paths in the band, one from each wire of \(\bd_i\)
to a vertex of \(\bd_{i+1}\). For this we may assume
that \(m>0\), so that \(1<i<n\). The shores at \(x_i\) are the sets that
separate the earlier from the later sites in \(J-x_i\), and \(L_i\) is
one of least cost \(m\). By Menger's theorem \(J-x_i\) has \(m\) pairwise
edge-disjoint paths from earlier to later sites. Each of them contains an
edge that bypasses \(x_i\), so each contains exactly one, and every such
edge lies on exactly one of the paths.

We regard one of these paths as a path of \(J'\) and follow it from the
wire of \(x_i\) on its bypassing edge onwards. From there on it has no
vertex in \(L_i\cup\{x_i\}\) and no further wire of \(x_i\). All edges
at a vertex of \(B_i\) lie in the band \(J'_i\), so the path stays in
\(B_i\) until it reaches \(\bd_{i+1}\), which it does because it ends at
a later site. Its part from the wire to its first vertex in \(\bd_{i+1}\)
is a path of the band, and we call these \(m\) parts the \emph{wire
paths} of \(\bd_i\).

In the same way, the paths that Menger's theorem
provides in \(J-x_{i+1}\), followed backwards from their wires of
\(x_{i+1}\), give the wire paths of \(\bd_{i+1}\). They are pairwise
edge-disjoint paths of the band from \(\bd_i\) to the wires of
\(\bd_{i+1}\), one for each wire. The two families may share edges, and we use them separately, one on
each side of the band cut.

On the side \(S_i\) we need \(c_i\) pairwise edge-disjoint paths from
\(\bd_i\) that end with the different edges of \(K_i\), such that every
wire of \(\bd_i\) is the start of one of them. To find them, we form an
auxiliary graph from the band by consolidating \(T_i\) to
a vertex \(\tau\) and the wires of \(\bd_i\) to a vertex \(\sigma\), and
by adding \(c_i-m\) new edges between \(\sigma\) and \(x_i\)
(Figure~\ref{fig:bands}, right). This number is not negative, because the
wire paths are crossing paths, and if \(m=0\), then \(\sigma\) is a new
vertex. A wire of \(\bd_i\)
has one edge in the band, so both \(\sigma\) and \(\tau\) have degree
\(c_i\).

We claim that, for every set of vertices that contains \(\sigma\) and
not \(\tau\), at least \(c_i\) edges of the auxiliary graph have exactly
one end in the set. If the set contains \(x_i\), this holds by the
definition of \(c_i\). If it does not, these edges include the \(c_i-m\)
new edges. They also include an edge of each of the \(m\) wire paths of
\(\bd_i\), because the part of a wire path up to its first vertex in
\(T_i\) is a path from \(\sigma\) to \(\tau\) in the auxiliary graph.

By Menger's theorem the auxiliary graph has \(c_i\) pairwise
edge-disjoint paths from \(\sigma\) to \(\tau\), which use every edge at
\(\sigma\) and every edge at \(\tau\). In the band they give \(c_i\)
pairwise edge-disjoint paths that start in \(\bd_i\), run in \(S_i\), and
end with the different edges of \(K_i\). A path whose first edge is new
starts at \(x_i\) once this edge is dropped, and every other path starts
at the wire of its first edge, so that every wire of \(\bd_i\) is the
first vertex of one of the paths.

The same construction on the other side, with the wire paths of
\(\bd_{i+1}\), gives \(c_i\) pairwise edge-disjoint paths that start with
the different edges of \(K_i\), run in \(T_i\), and end in \(\bd_{i+1}\),
one of them at each wire. Finally, for each edge of \(K_i\) we join the
path that ends with it to the path that starts with it, keeping the edge
once. A wire has only one edge in the band, so it is an end of the path
that contains it.
\end{proof}

We fix such a family \(\mathcal P_i\) of crossing paths for every band
and call it the \emph{packing} of the band. A site may be an interior
vertex of a packing path, whereas a wire is always an end.

\subsection{Colours}\label{sec:colours}
A wire of \(\bd_i\) is the end of exactly one path of \(\mathcal P_{i-1}\)
and of exactly one path of \(\mathcal P_i\). A route through the
wire uses the last edge of the first and the first edge of the second,
and the colours record which paths belong together in this way.

\begin{lemma}\label{lem:colours}
Every path of the packings \(\mathcal P_1,\ldots,\mathcal P_{n-1}\) can
be given one of the colours \(1,\ldots,b\) or be left \emph{ordinary},
such that the following hold.
\begin{enumerate}
\item Every band has exactly one path of each colour.
\item Every path with an end at a wire is coloured, so that an ordinary
path of \(\mathcal P_i\) leads from \(x_i\) to \(x_{i+1}\).
\item The paths of one colour in two consecutive bands \(J'_{i-1}\) and
\(J'_i\) have a common end in \(\bd_i\).
\end{enumerate}
\end{lemma}

\begin{proof}
We colour the packings one after the other, from \(\mathcal P_1\) to
\(\mathcal P_{n-1}\). In the band \(J'_i\) we first let every path that
starts at a wire of \(\bd_i\) inherit the colour of the path of
\(\mathcal P_{i-1}\) that ends at this wire, which is coloured by the
second property for \(J'_{i-1}\). Different wires are ends of different
paths of \(\mathcal P_{i-1}\), so the inherited colours are different.
Next we give further colours, different from these and from one another,
to the paths that start at \(x_i\) and end at a wire of \(\bd_{i+1}\).
This is possible because at most \(2(w-1)<b\) paths of the band meet a
wire.

Let \(q\) be the number of paths of \(\mathcal P_i\) that are coloured so
far. Since \(c_i\ge b\), at least \(b-q\) paths are uncoloured, and they
lead from \(x_i\) to \(x_{i+1}\). We give each of the \(b-q\) missing
colours to one of them, which yields the first two properties. For the
third, consider the paths \(P\) and \(P'\) of one colour in \(J'_{i-1}\)
and in \(J'_i\). If \(P\) ends at a wire, then the path of
\(\mathcal P_i\) that starts there has inherited its colour and is
therefore \(P'\). If \(P'\) starts at a wire, then it has inherited the
colour of the path that ends there, which is therefore \(P\). Otherwise
both paths have the site \(x_i\) as an end.
\end{proof}

We fix such a colouring, in which by the third property the paths of one
colour form a trail from \(x_1\) to \(x_n\), the \emph{trail of that
colour}. A
wire is an end of two paths of the packings, which have the same colour,
and we give the wire this colour as well. Different wires of one boundary
then have different colours. An edge of \(K_i\) lies on exactly one path
of \(\mathcal P_i\), and we give it the colour of this path or call it
ordinary. Hence the band cut \(K_i\) has one edge of each colour and
\(c_i-b\) ordinary edges.

In the chain of Figure~\ref{fig:toy}, again with its three vertices as
sites and with \(w=2\) and \(b=4\), each band has a packing of five
paths. One colour runs along the edge through
\(y\), the other three colours use parallel edges through \(x_2\), and
one ordinary path is left in each band.

\subsection{Pieces of bounded degree}\label{sec:pieces}
We cut \(J'\) into pieces of three kinds, in which all vertices are low,
so that Lemma~\ref{lem:bounded} applies to them. When we compare a band
with several successive bands of another graph in
Section~\ref{sec:join}, its left piece goes to the first of them and its
right piece to the last. With a single band, comparisons of the two
pieces need not send an ordinary cut edge to the same edge of its band
cut, and there we use the band piece.

A piece has vertices of four sorts, whose labels we keep apart: labels of different sorts are
not comparable. The vertices of \(B_i\) in a piece keep their labels, marks and
orders and all their edges. The wires of \(\bd_i\) are
labelled by the word \emph{left} and their colour, and those of
\(\bd_{i+1}\) by \emph{right} and their colour. The other two sorts are
stubs. Wires and stubs are unmarked, and their labels are compared by
equality.
\begin{itemize}
\item The \emph{band piece} of \(J'_i\) is obtained from the band by
splitting off its two sites, with the names \emph{left} for \(x_i\) and
\emph{right} for \(x_{i+1}\).
\item The \emph{left piece} of \(J'_i\) consists of the vertices of
\(S_i\) and of the edges of the band with an end in \(S_i\). Every edge
of \(K_i\) ends in a new vertex of degree one, a \emph{cut stub}, which
is labelled by the colour of the edge or by the word \emph{ordinary}.
Finally the site \(x_i\) is split off, with the name \emph{left}.
\item The \emph{right piece} of \(J'_i\) is formed in the same way from
\(T_i\) and \(x_{i+1}\), with the name \emph{right}.
\end{itemize}
Pieces have maximum degree below \(h\), because the vertices of a bag are
low in \(J\) and keep their degrees, a wire has one edge in its band, and
a stub has degree one. By Lemma~\ref{lem:bounded}, the pieces of each
kind, from all graphs with a line of sites and labels in \(Q\), are
well-quasi-ordered by ordered comparison.

We now say what a comparison of pieces gives for the bands themselves,
where \(J^*_j\) denotes a band of the subdivided graph \(J^{*\prime}\).
In \(J'\) and in \(J^{*\prime}\) the vertices
of \(J\) and of \(J^*\) keep their labels, marks and orders, with
segments in place of edges, and we give all wires, which are unmarked,
one new label. A \emph{left comparison} from a band \(J'_i\) to a band \(J^*_j\)
consists of a map \(\alpha\) on \(S_i\) and of a path of \(J^*_j\), the
route, for every edge of \(J'_i\) with an end in \(S_i\), and these have
the following three properties.
\begin{enumerate}
\item[(H1)] The map \(\alpha\) sends \(S_i\) injectively into \(S^*_j\),
the site \(x_i\) to \(x^*_j\), every wire to the wire of the same colour
and every other vertex to a vertex of \(B^*_j\). It satisfies the
conditions that an ordered comparison puts on labels and marks.
\item[(H2)] The route of an edge \(uv\) with both ends in \(S_i\) is a
path from \(\alpha(u)\) to \(\alpha(v)\) that runs inside \(S^*_j\). The route of an edge \(e\in K_i\) starts at the image of the
end of \(e\) in \(S_i\) and runs inside \(S^*_j\) up to its last edge,
which is an edge of \(K^*_j\) with the colour of \(e\), or an ordinary
one if \(e\) is ordinary.
\item[(H3)] The routes are pairwise edge-disjoint paths, they meet
\(\alpha(S_i)\) only in the images of the ends of their edges, and they
respect the orders at marked vertices.
\end{enumerate}
In~(H2) the route of an edge of \(K_i\) need not follow a path of the
packing. It may run anywhere inside \(S^*_j\) before it crosses the band
cut, and only its crossing edge is prescribed. A \emph{right comparison}
\(\beta\) from \(J'_i\) to \(J^*_j\) is defined in the same way for
\(T_i\), \(T^*_j\) and the sites \(x_{i+1}\) and \(x^*_{j+1}\), and in it
the route of an edge of \(K_i\) starts with an edge of \(K^*_j\) of the
same colour or kind.

\begin{lemma}\label{lem:pieces}
Let \(J'_i\) and \(J^*_j\) be bands of \(J\) and of \(J^*\), and let every
stub of a site be read as the site. For each cut-edge route, read its
cut-stub endpoint as the far endpoint of that route's terminal cut edge. If the label of \(x_i\) lies below that of
\(x^*_j\), then an ordered comparison from the left piece of \(J'_i\) to
that of \(J^*_j\) gives a left comparison from \(J'_i\) to \(J^*_j\). If
the label of \(x_{i+1}\) lies below that of \(x^*_{j+1}\), then an ordered
comparison between the right pieces gives a right comparison. If both
conditions hold, then an ordered comparison between the band pieces gives an ordered
comparison from \(J'_i\) to \(J^*_j\). It sends \(x_i\) to \(x^*_j\),
\(x_{i+1}\) to \(x^*_{j+1}\), every wire to the wire of the same boundary
and colour, and every vertex of \(B_i\) to a vertex of \(B^*_j\).
\end{lemma}

\begin{proof}
We apply Lemma~\ref{lem:stubs} to the sites \(x_i\) and \(x^*_j\). It
turns a comparison of the left pieces into an ordered comparison \(\psi\)
between these pieces with their sites restored, and \(\psi\) sends
\(x_i\) to \(x^*_j\). Labels of different sorts are not comparable, so \(\psi\) sends the
vertices of \(B_i\cap S_i\) to vertices of \(B^*_j\cap S^*_j\), and wires
and cut stubs to wires and cut stubs with the same labels. Since the wires of \(\bd^*_j\)
have different colours, every wire goes to the wire of its colour. We let
\(\alpha\) be the restriction of \(\psi\) to \(S_i\), for which~(H1) thus
holds.

A cut stub has degree one, so a route meets it only as an end.
Hence the route of an edge inside \(S_i\) runs inside \(S^*_j\), and the
route of an edge \(e\in K_i\) runs inside \(S^*_j\) until it ends at the
image of the cut stub of \(e\), by an edge of \(K^*_j\) that carries the
label of \(e\). This is~(H2), and~(H3) holds because \(\psi\) is an
ordered comparison. The other two statements follow in the same way, the
third with both sites of each band restored.
\end{proof}

\subsection{Joining across skipped bands}\label{sec:join}
We can now prove Theorem~\ref{thm:line}. The gap condition compares the
sequences of boundaries of two graphs, and each band of the earlier
graph then faces an interval of bands of the later one. We compare the
band with this interval, by its band piece or by its left and right
pieces, and we check at the
end that the comparisons of successive bands agree at their
common boundary.

The next lemma treats an interval of more than one band, where the
routes of the edges of \(K_i\) have to cross the bands that the vertex
map skips (Figure~\ref{fig:join}).

\begin{lemma}\label{lem:join}
Let \(J'_i\) be a band of \(J\), and let \(\lambda<\rho\). Suppose that
there are a left comparison \(\alpha\) from \(J'_i\) to \(J^*_\lambda\)
and a right comparison \(\beta\) from \(J'_i\) to \(J^*_\rho\), and that
\(c^*_j\ge c_i\) for every \(j\) with \(\lambda<j<\rho\). Then there is
an ordered comparison from \(J'_i\) to the union of the bands
\(J^*_\lambda,\ldots,J^*_\rho\) whose vertex map is \(\alpha\) on \(S_i\)
and \(\beta\) on \(T_i\).
\end{lemma}

\begin{proof}
We take \(\alpha\) on \(S_i\) and \(\beta\) on \(T_i\) as the vertex map.
It is injective, because the sets \(S^*_\lambda\) and \(T^*_\rho\) are
disjoint: two bands have at most a boundary in common, and
\(S^*_\lambda\) contains no vertex of \(\bd^*_{\lambda+1}\). By~(H1) the
map satisfies the conditions on labels and marks. An
edge inside \(S_i\) keeps its route under \(\alpha\), and an edge inside
\(T_i\) its route under \(\beta\). For \(e\in K_i\), the route under
\(\alpha\) ends with an edge \(f\) of \(K^*_\lambda\), and the route
under \(\beta\) starts with an edge \(g\) of \(K^*_\rho\). We join them by a trail \(\Gamma_e\) from the end of \(f\) in
\(T^*_\lambda\) to that of \(g\) in \(S^*_\rho\).
\begin{itemize}
\item If \(e\) has a colour, then \(f\) and \(g\) have the same colour,
and \(\Gamma_e\) is the part of the trail of that colour in
\(J^{*\prime}\) strictly between \(f\) and \(g\).
\item If \(e\) is ordinary, then \(f\) and \(g\) lie on ordinary paths
of \(\mathcal P^*_\lambda\) and \(\mathcal P^*_\rho\). The trail
\(\Gamma_e\) follows the first of these after \(f\) to
\(x^*_{\lambda+1}\), then one ordinary path of each band strictly between
\(J^*_\lambda\) and \(J^*_\rho\), and then the second from \(x^*_\rho\)
to the end of \(g\) in \(S^*_\rho\). We choose the ordinary paths in the bands between
differently for different edges \(e\), as we may, since such a band has
\(c^*_j-b\ge c_i-b\) ordinary paths and \(K_i\) has \(c_i-b\) ordinary
edges.
\end{itemize}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.22cm,y=1cm]
\begin{scope}[yshift=2.9cm]
\fill[black!10] (2.75,-0.85) rectangle (4.5,0.85);
\fill[black!20] (4.5,-0.85) rectangle (6.25,0.85);
\draw[dashed] (4.5,-1.0) -- (4.5,1.0);
\draw[line width=1.3pt] (3.9,0.45) -- (5.1,0.45);
\draw (3.9,-0.4) -- (5.1,-0.4);
\fill (3,0) circle (2pt);
\fill (6,0) circle (2pt);
\draw[fill=white] (3,0.5) circle (1.6pt);
\draw[fill=white] (6,0.5) circle (1.6pt);
\node at (3.62,0.02) {\small $S_i$};
\node at (5.38,0.02) {\small $T_i$};
\node[above] at (4.5,1.0) {\small $K_i$};
\node[left] at (2.7,0) {\small $J'_i$};
\end{scope}
\fill[black!10] (-0.25,-0.85) rectangle (1.5,0.85);
\fill[black!20] (7.5,-0.85) rectangle (9.25,0.85);
\foreach \x in {1.5,4.5,7.5}{\draw[dashed] (\x,-1.0) -- (\x,1.0);}
\draw[line width=1.3pt] (0.9,0.5) -- (1.5,0.5) -- (3,0.5) -- (4.5,0.5)
  -- (6,0) -- (7.5,0.45) -- (8.1,0.45);
\draw (0.9,-0.4) -- (1.5,-0.4) -- (3,0) -- (4.5,-0.4) -- (6,0)
  -- (7.5,-0.4) -- (8.1,-0.4);
\foreach \x in {0,3,6,9}{\fill (\x,0) circle (2pt);}
\foreach \x in {0,3,6,9}{\draw[fill=white] (\x,0.5) circle (1.6pt);}
\node[below=3pt] at (0,0) {\small $x^*_\lambda$};
\node[below=4pt] at (3,-0.05) {\small $x^*_{\lambda+1}$};
\node[below=4pt] at (6,-0.05) {\small $x^*_{\lambda+2}$};
\node[below=3pt] at (9,0) {\small $x^*_{\lambda+3}$};
\node[below] at (1.5,-1.0) {\small $K^*_\lambda$};
\node[below] at (7.5,-1.0) {\small $K^*_{\lambda+2}$};
\node[above] at (1.2,0.5) {\small $f$};
\node at (0.52,0.02) {\small $S^*_\lambda$};
\node at (8.5,0.02) {\small $T^*_{\lambda+2}$};
\node[above] at (7.8,0.5) {\small $g$};
\draw[-{Stealth[length=5pt]},black!60] (3.55,2.0) -- (0.85,0.95);
\draw[-{Stealth[length=5pt]},black!60] (5.45,2.0) -- (8.15,0.95);
\node at (1.75,1.62) {\small $\alpha$};
\node at (7.25,1.62) {\small $\beta$};
\end{tikzpicture}
\caption{A band \(J'_i\) of \(J\) (top) and a host interval of three
bands of \(J^*\) (bottom), so that \(\rho=\lambda+2\). Dashed lines are
band cuts, filled circles are sites and open circles are wires. The
comparisons \(\alpha\) and \(\beta\) send the two sides of \(J'_i\) into
the shaded sides of the first and the last host band. Only two routes
are drawn. A coloured cut edge (thick) continues along the trail of its
colour, here through a wire and then through a site. An ordinary cut
edge (thin) continues along ordinary paths, which meet at the skipped
sites.}
\label{fig:join}
\end{figure}

The trails \(\Gamma_e\) exist, because in the coloured case \(f\) and
\(g\) are the edges of their colour in \(K^*_\lambda\) and \(K^*_\rho\),
and both lie on the trail of that colour, and in the ordinary case the
ordinary paths lead from site to site, so that successive ones meet.

The trails so obtained are pairwise edge-disjoint. The routes of the
edges inside \(S_i\) and inside \(T_i\), and the parts of the other
trails that come from \(\alpha\) and \(\beta\), lie inside
\(S^*_\lambda\) and inside \(T^*_\rho\), except for the edges \(f\) and
\(g\), and they are edge-disjoint by~(H3). In particular different edges
\(e\) have different edges \(f\) and different edges \(g\). Every
\(\Gamma_e\) is made of parts of packing paths, and different edges \(e\)
therefore use different packing paths in each band, since their colours
differ or their ordinary paths do. The part of
a packing path of \(J^*_\lambda\) after its edge in \(K^*_\lambda\) lies
in \(T^*_\lambda\), and the part of a packing path of \(J^*_\rho\) before
its edge in \(K^*_\rho\) lies in \(S^*_\rho\). Hence \(\Gamma_e\) has no
edge inside \(S^*_\lambda\) or \(T^*_\rho\) and no edge of the two band
cuts.

For the same reason every vertex of \(\Gamma_e\) lies in \(T^*_\lambda\),
in \(S^*_\rho\) or in a band strictly between \(J^*_\lambda\) and
\(J^*_\rho\). None of these vertices lies in \(S^*_\lambda\) or in
\(T^*_\rho\), because \(\bd^*_{\lambda+1}\subseteq T^*_\lambda\) and
\(\bd^*_\rho\subseteq S^*_\rho\). The images of the vertices of \(J'_i\)
lie in \(S^*_\lambda\) and in \(T^*_\rho\), so \(\Gamma_e\) contains none
of them. The trail of \(e\) thus meets the images only at its two ends, and it
contains a path with the same first and last edge. This path starts with
the first edge of the route of \(e\) under \(\alpha\) and ends with the
last edge of its route under \(\beta\), as an ordered comparison requires
at marked vertices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:line}]
We start from an infinite sequence of decorated graphs with labels in
\(Q\), each with a line of sites and with the shores, the band cuts, the
packings and the colours chosen as above. To each of them we assign a
weighted path with the nodes \(\bd_1,\ldots,\bd_n\), in which the link
between \(\bd_i\) and \(\bd_{i+1}\) has weight \(c_i-b\). The label of
\(\bd_i\) has four entries: the label of \(x_i\), the right piece of
\(J'_{i-1}\) and the left piece of \(J'_i\), which meet at \(\bd_i\), and
the band piece of \(J'_i\).
A fixed symbol, which is comparable only with itself, stands for an
entry that does not exist at the first or the last node. By Section~\ref{sec:pieces} these labels
come from a product of four well-quasi-orders.

By Lemma~\ref{lem:gap} there are two of the graphs, an earlier one \(J\)
and a later one \(J^*\), and an embedding of the weighted path of \(J\)
in that of \(J^*\). It sends \(\bd_i\) to a node \(\bd^*_{j_i}\), with
\(j_1<\cdots<j_n\), and by the fixed symbol it sends the first node to the
first and the last to the last. For a band \(J'_i\) we write
\(\lambda=j_i\) and \(\rho=j_{i+1}-1\) and call
\(J^*_\lambda,\ldots,J^*_\rho\) its \emph{host interval}. The host
intervals of the bands of \(J\) follow one another and contain every band
of \(J^*\) once.

The embedding has three consequences for \(J'_i\). The labels of \(x_i\)
and \(x_{i+1}\) lie below those of \(x^*_\lambda\) and \(x^*_{\rho+1}\).
Every band \(J^*_j\) of the host interval satisfies
\(c^*_j-b\ge c_i-b\) and hence \(c^*_j\ge c_i\). Finally, there are
ordered comparisons from the left piece of \(J'_i\) to that of
\(J^*_\lambda\), from its right piece to that of \(J^*_\rho\) and from
its band piece to that of \(J^*_\lambda\).

From these we obtain an ordered comparison from \(J'_i\) to the union of
the bands of its host interval. If \(\lambda=\rho\),
Lemma~\ref{lem:pieces} gives it from the band pieces. A left and a right
comparison would not serve here: for an ordinary edge of \(K_i\), the
first prescribes an ordinary edge of \(K^*_\lambda\) with which its route
ends and the second one with which it starts, and these need not be the
same edge. If \(\lambda<\rho\), Lemma~\ref{lem:pieces} gives a left
comparison from \(J'_i\) to \(J^*_\lambda\) and a right comparison to
\(J^*_\rho\), which Lemma~\ref{lem:join} joins.

In both cases the comparison sends \(x_i\) to \(x^*_\lambda\) and
\(x_{i+1}\) to \(x^*_{\rho+1}\), the wires of \(\bd_i\) and of
\(\bd_{i+1}\) to the wires of the same colours in \(\bd^*_\lambda\) and in
\(\bd^*_{\rho+1}\), and the vertices of \(B_i\) to vertices of bags. This
is part of Lemma~\ref{lem:pieces} in the first case and of~(H1), for
\(\alpha\) and for \(\beta\), in the second.

Next we combine the comparisons of all bands of \(J\). Those for
\(J'_{i-1}\) and for \(J'_i\) agree on \(\bd_i\), since both send its
site to the site of \(\bd^*_{j_i}\) and each of its wires to the wire of
the same colour there. Their host intervals share no edge and only the
vertices of \(\bd^*_{j_i}\), to which each of the two comparisons sends
the vertices of \(\bd_i\) and no others. The
host intervals of two bands that are not consecutive are disjoint. We
therefore obtain an injective map on \(V(J')\), and a vertex of the host
interval of \(J'_i\) that is an image under it is the image of a vertex
of \(J'_i\). Hence the route of an edge of \(J'_i\), which lies in that
host interval, meets the images only at its ends, while routes of edges of
different bands are edge-disjoint because they lie in different host
intervals.

A marked vertex of \(J\) lies in a bag, and the segments at this vertex
all lie in one band, so the comparison for that band respects its order.
We have thus obtained an ordered comparison from \(J'\) to
\(J^{*\prime}\), which sends wires to wires and vertices of \(J\) to
vertices of \(J^*\).

It remains to pass from \(J'\) to \(J\). For an edge \(e\) of \(J\) we
concatenate the routes of the segments of \(e\). The result is a trail
in \(J^{*\prime}\) between the images of the ends of \(e\) that meets no
other image of a vertex of \(J\). A wire of \(J^{*\prime}\) has degree
two and is not an end of the trail, so the trail traverses every
subdivided edge that it enters from end to end. Replacing these by the
edges of \(J^*\) gives pairwise edge-disjoint trails in \(J^*\), which
contain routes of an ordered comparison from \(J\) to \(J^*\).
\end{proof}

\section{Excluded graphs and the countable case}\label{sec:consequences}

\subsection{Finitely many excluded graphs}

\begin{proof}[Proof of Corollary~\ref{cor:obstructions}]
If each of two finite graphs has a strong immersion in the other, then
they have equally many vertices and edges, so every route is a single
edge and the two graphs are isomorphic. Strong immersion is therefore a
partial order on isomorphism types, and only finitely many types lie
below a given one. Let \(\mathcal H\) consist of the types outside
\(\mathcal K\) that are minimal among the types outside \(\mathcal K\).
Every graph outside \(\mathcal K\) has a member of \(\mathcal H\)
immersed in it, and no graph in \(\mathcal K\) does, since \(\mathcal K\)
is closed. No member of \(\mathcal H\) has a strong immersion in another,
and so \(\mathcal H\) is finite by Theorem~\ref{thm:main}.

It remains to test in polynomial time whether a fixed graph \(H\) has a
strong immersion in a given graph \(G\). We try every injection
\(\phi\colon V(H)\to V(G)\). For a given \(\phi\) we subdivide every edge
of \(G\) once, loops included, and in the resulting graph we replace
every image \(\phi(v)\) by vertices of degree one, one at the end of each
edge at \(\phi(v)\), which we call the \emph{leaves} of \(\phi(v)\). We
call the result \(G_\phi\). Every leaf is adjacent to a
subdivision vertex, and a loop at an image, or an edge between two
images, is now a path of two edges between two leaves.

We also try every way to choose, for each edge of \(H\) with ends \(u\)
and \(v\), a leaf of \(\phi(u)\) and a leaf of \(\phi(v)\), such that no
leaf is chosen twice. For a loop at \(v\) these are two different leaves
of \(\phi(v)\). Since \(H\) is fixed, the number of choices is polynomial
in the size of \(G\). We claim that \(H\) has a strong immersion in \(G\)
with vertex map \(\phi\) if and only if, for one of these choices,
\(G_\phi\) has edge-disjoint paths that join the two leaves
chosen for each edge of \(H\).

Suppose first that \(G_\phi\) has such paths. A leaf has degree one, so
the interior vertices of the paths are not leaves. When we identify the
leaves of each image again, and put back every image that has no
leaves, the paths become pairwise edge-disjoint paths
and circuits of the subdivided graph that meet the images only at their
ends. A subdivision vertex has degree two and is not an end, so each
traverses every subdivided edge that it enters from end to end.
Replacing these by the edges of \(G\) gives the routes of a strong
immersion, in which a circuit of two segments becomes a loop.

Conversely, the routes of a strong immersion with vertex map \(\phi\)
become paths and circuits of the subdivided graph. The first and the
last edge of each of them lie at the images of the ends of its edge, and
they are different edges, also for the circuit of a loop, which now has
at least two edges. These edges determine leaves as above, no leaf
twice, because the routes are edge-disjoint. Since the routes meet the
images only at their ends, they are paths of \(G_\phi\) between the
leaves that they determine.

Finally we test for the edge-disjoint paths in the line graph of
\(G_\phi\), which has one vertex for each edge, two of them adjacent when
the edges share an end. Each leaf lies on one edge, and different leaves
lie on different edges. The edges of pairwise edge-disjoint paths between
the pairs of leaves form pairwise vertex-disjoint paths of the line
graph between the pairs of their edges. Conversely, the vertices of a
path of the line graph between the edges at two leaves form a connected
set of edges of \(G_\phi\), which contains a path between the two leaves,
and vertex-disjoint paths of the line graph use disjoint sets of edges.
For a fixed number of pairs, the algorithm of Robertson and Seymour
decides in polynomial time whether the vertex-disjoint paths
exist~\cite[Section~1]{rs13}. Its proof of correctness uses
theorem~(10.2) of~\cite{rs13}, whose proof they gave later~\cite[Section~8]{rs22}.
\end{proof}

\subsection{The countable case}\label{sec:countable}
Nash-Williams made his conjecture for infinite graphs too, and Andreae
refuted it with an infinite antichain of uncountable graphs, leaving the
countable case open~\cite[Theorem~3 and p.~132]{andreae03}. Our proof
does not reach it, because its minimal bad sequence minimizes the number
of vertices, and a part cut from a countable graph can be as large as
the graph itself.

For trees Nash-Williams proved the conjecture in the paper in
which he made it. A strong immersion of one tree in another is a
subdivision of the first contained in the second, and
he showed the stronger property that finite and infinite trees are
better-quasi-ordered by subdivision~\mbox{\cite[Theorem~2]{nash65}}. In
a graph of maximum degree three the routes of a strong immersion again
form a subdivision, since two edge-disjoint paths cannot have a common interior
vertex. This case is V\'azsonyi's conjecture, as Nash-Williams
observed~\cite[p.~698]{nash65}, and for countable graphs we do not know
the answer even here.
\emph{Are countable graphs well-quasi-ordered by strong immersion?}

\appendix
\section{Lean verification and finite tests}\label{app:checks}
The companion files contain a Lean formalization of the proofs of
Theorems~\ref{thm:main} and~\ref{thm:ordered} and finite tests of their
constructions. The companion README lists a Lean declaration for every
numbered statement of Sections~\ref{sec:architecture} to~\ref{sec:line},
says whether it proves the statement as printed or in a stronger form,
and gives the commands for the build and the tests.

\subsection*{Lean verification}
Lean proves both main theorems in \texttt{PrintedTopLevel.lean}.
In the namespace \texttt{ImmersionAssembly}, the declaration
\texttt{FiniteMultigraph.wqo} proves Theorem~\ref{thm:main} and
\texttt{FiniteGraph.ordered\us fixed\us clique} proves
Theorem~\ref{thm:ordered}.

Applied to Theorem~\ref{thm:main}, the
declaration \texttt{FiniteMultigraph.finite\us obstructions} proves that
the finitely many excluded graphs of Corollary~\ref{cor:obstructions}
exist. The polynomial-time test of Section~\ref{sec:consequences} is
proved in the text only and is not formalized.

The formal proof follows the route of the paper. Every numbered
statement of Sections~\ref{sec:architecture} to~\ref{sec:line} has a
declaration that proves it as printed or in a stronger form, and the
proofs of the main results use all of these declarations, as a script
that follows their proof terms confirms. Propositions~\ref{prop:descent}
and~\ref{prop:planted}, for instance, are proved with marks on the
vertices of degree at most \(m\) for every \(m\ge k\), and
Lemma~\ref{lem:gap} for weights in any linear well-quasi-order. Menger's
theorem, which the text cites, is proved in Lean by integral flows. The
formal proof of the earlier version, through tree-cut decompositions,
is kept in a separate archive.

Lean also proves the two imported theorems in the forms that we use. For
Theorem~\ref{thm:dw} it proves the theorem of Dvo\v{r}\'ak and
Wollan~\cite[Theorem~5]{dw} for an excluded clique. This proof uses Mader's splitting-off
theorem~\cite[Theorem~10]{mader}, which Lean proves at a vertex of degree at
least four that meets no cut edge, by the argument of Frank~\cite{frank}. For Lemma~\ref{lem:bounded} it
proves the case of the theorem of Robertson and
Seymour~\cite[Theorem~1.6]{rs23} with all hyperedges marked. This proof takes the checked proofs of rooted clique
routing~\cite[(5.4)]{rs13} and of the patchwork
theorem~\mbox{\cite[(11.2)]{rs20}} from the \texttt{GraphMinor}
library~\cite{graphminorlean}.

The Lean definitions differ in form from those of
Section~\ref{sec:architecture}. A marked vertex carries the list of its
incident edges in the prescribed order. For an ordered comparison,
replacing each edge in this list by the edge that its route uses at the
image vertex must give the complete list there, and the image of an
unmarked vertex must be unmarked. In a
loopless graph a route is given by its set of edges together with its
first and last edge. When both ends of the route are branch vertices, as
they are in an immersion, \texttt{Route.exists\us path} extracts from it
a path with this first and last edge. For
graphs with loops, Lean uses edge-disjoint trails and proves that they
have the required path or circuit representatives.

The development uses Lean~4.35.0, and its manifest pins the revisions of
Mathlib and \texttt{GraphMinor}. An axiom audit covered all 7,210
declarations of its 167 modules. Every one of them, the two main theorems
included, depends only on the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. Lean's kernel checker
replayed all 167 modules, and the independent checker Nanoda checked the two main theorems and
the existence statement of Corollary~\ref{cor:obstructions} with these
axioms.

\subsection*{Finite tests}
Eight Python scripts test the constructions of Sections~\ref{sec:tree}
to~\ref{sec:consequences} on finite samples, with fixed seeds and saved
outputs. The scripts for the bands check Lemmas~\ref{lem:shores}
to~\ref{lem:colours} directly. The others build their comparisons by the
recipe of the proof that they test, and one checker, written from the definitions of
Section~\ref{sec:architecture}, decides whether the walks so built
are pairwise edge-disjoint trails that meet the images only at their
ends, and whether the routes that they contain form an ordered
comparison.

The scripts cover the gluing of Lemma~\ref{lem:glue} on 160 pairs of
graphs with cuts of one to four edges, and the limbs and the families of
largest union of Lemmas~\ref{lem:limb} and~\ref{lem:torso} on 300 planted
graphs. They cover the shores, bands, packings and colours of
Lemmas~\ref{lem:shores} to~\ref{lem:colours} on 120 lines of sites with
375 bands, the join of Section~\ref{sec:join} for host intervals of one,
two and more bands on 24 pairs of lines, and the padding of
Section~\ref{sec:reduction} with Lemma~\ref{lem:stubs} on 64 pairs. The
last script compares the test of Section~\ref{sec:consequences} with a
direct search for strong immersions. It does so for all 384,552 pairs of
a graph with at most three vertices and three edges and a graph with at
most four vertices and five edges, loops and parallel edges included,
and for 300 larger random pairs.

All checks pass, and every script has a control that violates a
hypothesis and is rejected. In 53 of 141 families of limb sets that are
maximal but not of largest union, for example, the conclusion of
Lemma~\ref{lem:torso} fails, and in 111 of the 371 bands of lines laid out
with separators that are not all of least cost, no packing uses every wire. Errors put into the constructions on purpose each make a test fail.

The tests have three limits. The gluing, the join and the padding start
from comparisons that are known by construction, no script covers
Theorem~\ref{thm:dw}, Lemma~\ref{lem:weak} or Lemma~\ref{lem:gap}, and
the paths of Section~\ref{sec:consequences} are found by exhaustive
search.

\end{document}